\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage{enumitem}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A Finitely Based Permutation Class Without a Proper Growth Rate},pdfauthor={Ruilin Shi}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\DeclareMathOperator{\Av}{Av}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\dom}{dom}
\DeclareMathOperator{\im}{im}
\setlist{itemsep=2pt,topsep=5pt}
\title{A Finitely Based Permutation Class\\ Without a Proper Growth Rate}
\author{Ruilin Shi\thanks{Department of Mathematics, Duke University, Durham, NC 27710, USA.
\href{mailto:ruilin.shi@duke.edu}{\texttt{ruilin.shi@duke.edu}}}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Let $a_n(B)$ count the permutations of length $n$ that avoid
every classical pattern in $B$. We construct a fixed finite set
$B$ for which the class of avoiders has no proper growth rate,
that is, $a_n(B)^{1/n}$ does not converge. This disproves
a conjecture presented by Vatter in 2005 and answers Question 2.4
of Pantone and Vatter. For some positive rational numbers
$c_+,c_-$ with $2c_+<c_-<3c_+$, the lower limit along
$n=\lfloor c_+4^h\rfloor$ exceeds the upper limit along
$n=\lfloor c_-4^h\rfloor$.

The proof uses finitely many local conditions on linear orders
and ten partial injections. On $4^h$ elements all ten injections
can be bijections. On $2\cdot4^h$ elements at least one must be
undefined on a fixed positive fraction of the set. We turn these
missing images into a loss in the number of ways to interleave
blocks in a colored permutation. We then encode the colors by
ordinary permutation patterns while preserving the exponential gap.
\end{abstract}

\section{Introduction}

Write $S_n$ for the permutations of $[n]=\{1,\ldots,n\}$, including
the empty permutation $\emptyset$ for $n=0$. For $\pi\in S_n$ write $|\pi|=n$.
A permutation $\pi$ \emph{contains} $\sigma\in S_k$ if some $k$ entries
of $\pi$, read from left to right, have the same relative order as
$\sigma$. Otherwise $\pi$ \emph{avoids} $\sigma$. For example, the
entries $4,5,2$ of $41532$ form an occurrence of $231$. We impose no
adjacency conditions. For a set $B$ of nonempty permutations put
\[
 \Av(B)=\{\pi:\pi\text{ avoids every member of }B\},\qquad
 a_n(B)=|\Av(B)\cap S_n|.
\]
We abbreviate $\Av(\{\beta_1,\ldots,\beta_s\})$ to $\Av(\beta_1,\ldots,\beta_s)$.
A \emph{permutation class} is a set closed under taking patterns.
Its \emph{basis} consists of the minimal permutations outside it under
containment. A class is \emph{proper} if it omits a permutation and
\emph{finitely based} if it can be written as $\Av(B)$ with $B$ finite.

The \emph{lower growth rate} and \emph{upper growth rate} of $\Av(B)$ are
\[
       \liminf_{n\to\infty}a_n(B)^{1/n}
       \quad\text{and}\quad
       \limsup_{n\to\infty}a_n(B)^{1/n},
\]
respectively. When they agree, we call their common value the
\emph{proper growth rate} of the class. Both are finite for every
proper class. Indeed, Marcus and
Tardos~\cite[Theorem~1 and Corollary~2]{MT} proved the matrix conjecture
of F\"uredi and Hajnal~\cite{FH} and, by the reduction of
Klazar~\cite[Theorem~1]{Klazar00}, the Stanley--Wilf conjecture.
This gives $a_n(B)\le K^n$ for some $K$ depending only on one
chosen member of $B$.

For $B=\{\beta\}$ with $|\beta|\ge2$, Arratia~\cite[Theorem~1]{Arratia}
proved $a_{m+n}(B)\ge a_m(B)a_n(B)$. Concatenate two avoiders,
placing all values of the second above all those of the first, or
all below. A pattern meeting both parts starts below its last
entry in the first construction and above it in the second.
Thus one construction works for every pair of avoiders, and the
inputs are recoverable for fixed $m,n$. Writing $n=qk+r$ with
$0\le r<k$ gives $a_n(B)\ge a_k(B)^q$, since $a_r(B)\ge1$.
Hence the lower growth rate is at least $a_k(B)^{1/k}$ for every
$k\ge1$, so the class has a proper growth rate.

With several forbidden patterns the two concatenations can both fail.
For instance, the first concatenation of two copies of $21$ gives
$2143$, and the second concatenation of two copies of $12$ gives
$3412$. Thus neither works for $\Av(2143,3412)$. At Permutation
Patterns 2005, Vatter presented the conjecture that every proper
finitely based class has a proper growth rate, recorded by Elder and
Vatter~\cite[\S4, p.~5]{EV}. The more general question for all
proper classes appears in Vatter's thesis~\cite[Conjecture~2.6.1]{Vthesis},
Klazar's survey~\cite[Problem~1]{Klazar08} and Vatter's
survey~\cite[Conjecture~1.1 in the preprint]{Vsurvey}.
It is also a special case of the conjecture of Balogh, Bollob\'as
and Morris~\cite[Conjecture~8.1]{BBM} on families of ordered graphs
closed under taking induced subgraphs. Indeed, give $\pi\in S_n$
the graph on $1<\cdots<n$ with an edge $ij$ for $i<j$ exactly when
$\pi(i)>\pi(j)$. This ordered graph determines all comparisons of
values, and restricting to a set of vertices gives the graph of the
corresponding pattern.

Pantone and Vatter~\cite[Theorem~1.1]{PV} disproved the general
conjecture. Their example has an infinite basis. They asked
whether every proper finitely based permutation class has a proper
growth rate~\cite[Question~2.4]{PV}. We answer this question in the negative.

\begin{theorem}\label{thm:main}
There are a finite nonempty set $B$ of nonempty permutations and
positive rational numbers $c_+,c_-,\lambda$, with $2c_+<c_-<3c_+$,
such that, for $n_h^\pm=\lfloor c_\pm4^h\rfloor$ and $a_n=a_n(B)$,
\[
   \limsup_{h\to\infty} a_{n_h^-}^{1/n_h^-}
          < \lambda <
   \liminf_{h\to\infty} a_{n_h^+}^{1/n_h^+}.
\]
The set $B$ and the three constants can be computed by a terminating
algorithm.
\end{theorem}

The two sequences alternate for large $h$. In particular the same
finite list forces a decrease and then an increase in the $n$th roots
within each interval from $n_h^+$ to $n_{h+1}^+$. The list in the proof
is very large. We describe it by finite tests and give bounds on their
sizes.

\subsection{Why a finite basis presents a different problem}

For each positive integer $w$, Pantone and Vatter start with grid classes
$\mathcal G_i$ of common proper growth rate $9w$. They cut the plot into
rectangular cells, allowing a fixed class of proper growth rate $w$ in
each permitted cell and no points elsewhere. A bipartite graph has one vertex for
each row and each column, with an edge for each allowed cell.
Each vertex has degree three, and the length of a shortest cycle
tends to infinity. Hence the edges used by a fixed finite permutation
in a sufficiently late grid form a forest. The spectral radius
(the largest absolute eigenvalue of the adjacency matrix) drops
from $3$ for the whole graph to less than $2\sqrt{2}$ for this forest. Using this drop and a bound on
the number of possible ordered forests, they show that the class
$\mathcal Q$ of permutations appearing in infinitely many $\mathcal G_i$
has upper growth rate at most $8(w+513)<9w$ for $w\ge4105$
\cite[Propositions~5.2--5.4 and~6.3]{PV}.
They adjoin to $\mathcal Q$ successively longer initial parts of
suitably chosen grids. At some lengths a whole level of a large grid
is present. At intervening lengths earlier additions have ended and
all later ones contribute only elements of $\mathcal Q$.

There is a precise reason one cannot obtain the same gap by retaining
finitely many of their prohibitions. If $\mathcal Q\subseteq\Av(F)$
and $F$ is finite, each member of $F$ lies in only finitely many
$\mathcal G_i$. Beyond the last of these exceptions, the entire class
$\mathcal G_i$ lies in $\Av(F)$, by closure under taking patterns.
Thus the lower growth rate of $\Av(F)$ is at least $9w$
\cite[Propositions~6.4 and~6.5]{PV}.
Our construction uses fixed restrictions that are checked at all
lengths. The cost of satisfying them depends on the length.

\subsection{Related results}

For classes of small upper growth rate, structural results imply
existence of a proper growth rate. Kaiser and Klazar~\cite[Theorem~3.8]{KK} classified the rates
below $2$. Vatter extended the range first to approximately $2.20557$
\cite[Theorem~6.4]{Vsmall} and then proved existence whenever the
upper growth rate is less than the positive root
$\xi_0\simeq2.30522$ of $x^5-2x^4-x^2-x-1$
\cite[proof of Theorem~9.7]{Vcount}.
Pantone and Vatter~\cite[Theorem~8.3]{PVsmall} classified the possible
rates below $\xi_0$. For finitely based classes, Brignall and Opler
have announced rationality of the ordinary generating function
when the upper growth rate is below $(3+\sqrt5)/2$
\cite[Theorem~1]{BO}.

Pantone and Vatter~\cite[Corollary~2.3]{PV} proved that a proper
class has a proper growth rate whenever its ordinary generating function
is \emph{D-finite}, that is, satisfies a nonzero homogeneous linear
differential equation with polynomial coefficients.
Equivalently, the coefficients are \emph{P-recursive}, meaning
that they satisfy a nontrivial linear recurrence
with polynomial coefficients in $n$~\cite[Theorem~1.5]{Stanley}.
Noonan and Zeilberger~\cite[p.~382]{NZ} conjectured such a recurrence
for any fixed finite list of patterns with prescribed occurrence
counts. Garrabrant and Pak~\cite[Theorem~1.2 of the preprint]{GP}
disproved this even when all prescribed counts are zero.

Non-D-finiteness alone does not force oscillation. For example,
Zinn-Justin~\cite[Theorems~1.1 and~1.2]{ZJ} proved non-D-finiteness
for $\Av(4123,4231,4312)$ and $\Av(4123,4312)$. For both classes
Albert, Homberger, Pantone, Shar and Vatter~\cite[Conjectures~5.3
and~5.4 of the preprint]{AHPSV} conjectured the stronger assertion
that no nonzero polynomial relation holds among the generating
function, its derivatives and the variable. Both classes admit the
first concatenation described above and hence have proper growth rates.

A \emph{natural class} consists of all finite patterns occurring in
$\pi(1),\pi(2),\ldots$ for a single bijection $\pi$ of the positive integers. In a recent preprint,
Schubr~\cite[Theorem~2.1 and Proposition~2.2]{Schubr} constructs
natural classes with arbitrarily large ratios of upper to lower
growth rates and shows, using the tail structure of Atkinson, Murphy
and Ru\v{s}kuc~\cite[Lemma~3.2]{AMR}, that finitely based proper
natural classes have proper growth rates. In particular, the
class in Theorem~\ref{thm:main} cannot be natural.

\subsection{Outline of the proof}

An avoidance class must allow arbitrary deletions. We therefore
cannot insist that the points of each permutation represent a
complete set of words of some length. We can require small sets
of points to satisfy comparisons that hold for words. The idea
is to make the number of permutations large only when these local
conditions hold for a system in which very few images are missing.

\paragraph{Recovering digits.}
In Section~\ref{sec:dyadic} we put $48$ linear orders on the words
of length $h$ over a four-letter alphabet. Comparing two words in
these orders tells us how they first differ and what follows that
difference. We also specify ten bijections on the words.
We test a set with digit labels, orders and partial injections on at
most five elements at a time. Different tests may use words of
different lengths. Without assuming a common realization, we recover
successive partitions by prefixes wherever all four branches are
present. If few images are missing, a variance estimate controls the
largest error along a path in these partitions, uniformly in the
depth. On about $2\cdot4^h$ elements we would need about half an
element in almost every part at depth $h+1$. This is impossible.

\paragraph{Counting interleavings.}
Section~\ref{sec:blocks} constructs blocks that can be recognized
by small patterns. In Section~\ref{sec:encodegap} each of the $48$
orders is represented on a separate strip of positions and on a
separate strip of values. A block connects an element in one strip
to its image in another. At each element we interleave the entries
of its incident blocks. Complete systems on $4^h$ words give many
independent choices. At twice the length we must count \emph{every}
avoider, including those formed by deletions. If many points lie in
blocks that are too short or fail our recognition tests, a bound on
the generating polynomial for such blocks gives an exponential loss.
Otherwise the result on partial injections forces many interleavings
to use fewer blocks. The saving exceeds the cost of specifying where
this occurs.

\paragraph{Eliminating the colors.}
In Section~\ref{sec:ordinary} we replace each colored point by
a block that records its color. Suppose a colored permutation
has $k$ points and each block has length close to $M'$. The
resulting permutation has length close to $kM'$. Conversely, its
length almost determines $k$. We use this observation in the upper
bound, with a separate estimate for inflations in which many blocks
are short or their colors cannot be recovered. For the lower bound,
our examples use every color equally often. Rounding the frequency
of each possible block gives a prescribed length with a loss of
only a polynomial factor. Section~\ref{sec:effective} specifies all
the finite choices.

We use natural logarithms. All estimates as the length tends to
infinity keep the forbidden list fixed.

\section{A restriction on the size of a system of orders and maps}
\label{sec:dyadic}

A partial injection on a set $S$ is an injective map from a subset
of $S$ to $S$. We write $x\longrightarrow y$ for a specified
image $f(x)=y$. We will use conditions under which deleting elements
and erasing arrows are both permitted. This is important when the
elements and arrows will themselves be witnessed by patterns.

Uniform estimates on graphs of bounded degree have been used
before to restrict the possible sizes of finite structures. For example, Adler, K\"ohler and Peng~\cite[Lemma~3.10
of the preprint]{AKP} describe bounded-degree structures whose
nonempty finite models have the sizes of complete rooted trees.
They put a graph on each level in which every set of at most half
the vertices has at least a fixed positive fraction of its size in
edges to its complement. Here we work on the leaves alone.
We need a restriction that persists when a small proportion of the
arrows can be missing, with no requirement that any given arrow
exist.

\subsection{Maps on words}

Let $\mathbb F_2$ be the field with two elements. A digit is a vector
in $V=\mathbb F_2^2$. We denote the four digits by $00,01,10,11$. Let $\mathcal W_j=V^j$ be the set of words of length
$j$, including just the empty word when $j=0$. A prefix is an
initial segment. We view the words of lengths $0,\ldots,h$ as a
rooted tree in which the children of $w$ are the four words $wa$,
$a\in V$.
Identify a word $(x_1,\ldots,x_j)$ with the vector polynomial
$\sum_{i=1}^j x_i t^{i-1}$ modulo $t^j$.
Use the following fixed list $G$ of bijections on every $\mathcal W_j$.
All ten maps fix the empty word in $\mathcal W_0$. For $j\ge1$ the list consists of
the following maps.
\begin{itemize}
\item Add $(1,0)$ or $(0,1)$ to the constant coefficient.
\item Apply any invertible constant two by two matrix over
$\mathbb F_2$.
\item Apply $I+tE_{12}$ or $I+tE_{21}$, where $E_{ab}$
has a single $1$ in position $(a,b)$ and zeros elsewhere.
\end{itemize}
The list has ten entries, since the two columns of an invertible
matrix can be chosen in $3\cdot2$ ways. We keep the indices
distinct even when two maps coincide at a given length. With $A_g,B_g$
constant matrices and $c_g\in V$, write the maps as
\[
                g x=(A_g+t B_g)x+c_g .
\]
For $g\in G$ and $j\ge1$ this gives
\begin{equation}\label{eq:action}
       (gx)_1=A_g x_1+c_g,\qquad
       (gx)_{i+1}=A_g x_{i+1}+B_g x_i\quad(1\le i<j).
\end{equation}
Since $A_g$ is invertible, $g$ sends the children of each prefix
bijectively to the children of its image. In particular $g$
preserves the length of the longest common prefix of two words.

For functions on $\mathcal W_h$ we write $\mathbb E$ for the uniform average,
$\langle F,H\rangle=\mathbb E(F\overline H)$, $\|F\|_2^2=\mathbb E|F|^2$
and $\Var F=\|F-\mathbb E F\|_2^2$. Our next inequality says that
a function which changes little under all ten maps is close to
a constant, with a bound independent of $h$. The bound also
follows from Kassabov~\cite[Theorem~2.2 of the preprint]{Kassabov}.
For comparison, take one variable, reduce the coefficients modulo
$2$ and send the variable to $t$ in $\mathbb F_2[t]/(t^h)$.
The resulting affine maps act on functions by $F\mapsto F\circ g^{-1}$,
preserving the norm and the mean. The generators in that theorem
map into our list. Only constants are fixed by all translations,
since any word is a translate of any other. Thus on the space of
mean-zero functions the theorem gives
$\|F\circ g-F\|_2\ge 1/M(1)$ for some $g\in G$ whenever
$\|F\|_2=1$, where $M(1)<14.92<20$ in Kassabov's notation.
Here $g$ and $g^{-1}$ give the same norm difference.
We give a short proof adapted to this quotient, using the
three-way partition in Shalom's argument~\cite[Lemma~3.3]{Shalom}.

\begin{lemma}\label{lem:fourier}
With uniform probability on $\mathcal W_h$, for every $h\ge1$ and every complex function $F$ on $\mathcal W_h$,
\[
 \|F-\mathbb E F\|_2^2\le
     400\sum_{g\in G}\|F\circ g-F\|_2^2 .
\]
\end{lemma}
\begin{proof}
Constant functions give equality.
Otherwise subtract the mean and normalize to $\|F\|_2=1$. Identify
frequencies with pairs of bit strings $(a,b)$ of length $h$
by the functions
\[
          \chi_{a,b}(x,y)=(-1)^{a\cdot x+b\cdot y},
\]
where $x,y$ are the two coordinate strings of the word, indexed
from zero for the powers of $t$. The $4^h$ functions $\chi_{a,b}$ form an orthonormal
basis. Indeed, for two distinct pairs the inner product vanishes
by summing over a coordinate on which they differ. In the expansion
$F=\sum_\omega u_\omega\chi_\omega$, with $\omega=(a,b)$,
we have $u_0=0$ and $\sum_\omega|u_\omega|^2=1$.
Thus $\mu(\omega)=|u_\omega|^2$ is a probability measure on
the nonzero frequencies.
Put $\mathcal E=\sum_{g\in G}\|F\circ g-F\|_2^2$.
Translation by the first constant coordinate vector changes the
sign precisely when $a_0=1$, so its squared norm difference is
$4\mu\{a_0=1\}$. Using also the other translation,
the mass with a nonzero bit at index zero in either string
is at most $\mathcal E/4$. A linear map in $G$ permutes the frequencies
and moves the mass of any set by at most $\sqrt{\mathcal E}$. Indeed, let $u,v$ be the coefficient vectors before and
after applying the map, with the ordinary Euclidean norm.
The numbers $|u_\omega|^2-|v_\omega|^2$ sum to zero, so the
absolute change on any subset is at most
\[
 \tfrac12\sum_\omega \big|\,|u_\omega|^2-|v_\omega|^2\,\big|
 \le \tfrac12\|u-v\|_2\big(\|u\|_2+\|v\|_2\big)=\|u-v\|_2,
\]
by Cauchy--Schwarz. The last norm equals the norm of the difference
of the two functions.

The first nonzero pair of bits has one of the three nonzero
values in $\mathbb F_2^2$. The corresponding masses are
within $\sqrt{\mathcal E}$ of $1/3$ because the transposed constant
matrices act transitively. For the shear $I+tE_{12}$ the frequency map is
\[
                (a,b)\longmapsto(a,b+(a_1,\ldots,a_{h-1},0)),
\]
as we see by taking the dot product of $a$ with $ty$. Whenever the first nonzero pair has first
bit one and its index is positive, the image has first nonzero
pair $(0,1)$ one place earlier. This source set has mass
at least $2/3-\sqrt{\mathcal E}-\mathcal E/4$, by excluding type $(0,1)$ and
index zero. Allowing another $\sqrt{\mathcal E}$ for the shear gives
\[
       1/3+\sqrt{\mathcal E}\ \ge\ 2/3-2\sqrt{\mathcal E}-\mathcal E/4 .
\]
This is impossible if $\mathcal E\le 1/400$, including when $h=1$.
\end{proof}

\subsection{Recording neighboring digits by finitely many orders}

Label each word in $\mathcal W_h$, $h\ge1$, by its first digit. Give $\mathcal W_h$ the following fixed list of linear orders.
Use the two ways of pairing consecutive digits
\[
 \big((x_1,x_2),(x_3,x_4),\ldots\big),\qquad
 \big((*,x_1),(x_2,x_3),\ldots\big).
\]
Pad a final unpaired digit on the right with $*$. For each
pairing use lexicographic order of the resulting symbols.
Use each of the $24$ cyclic rotations of a fixed linear order
of the alphabet $(V\cup\{*\})^2\setminus\{(*,*)\}$ as the
alphabet order. This gives $T=48$ indexed orders, possibly with
repetitions.

For any two distinct words $x,y$, comparing them in all orders
of one pairing determines the ordered pair of symbols where
the paired words first differ. Indeed as the first symbol in
the alphabet rotates past one of these two symbols, the
comparison changes, with the direction of change identifying
which of the two it was. In one pairing the discrepancy is
in the first digit of that symbol, and in the other it is in
the second digit. Hence we can read $\Delta(x,y)$, the digit of $x$
at the first disagreement, and $J(x,y)$, its digit just after
that, possibly $*$. The values for $y$ are obtained by
exchanging the arguments. For example, writing $a,b,c,d$ for four
different digits, consider $abcd$ and $abda$. In the first pairing the first different symbols
are $(c,d)$ and $(d,a)$. In the second they are $(b,c)$ and $(b,d)$. Thus $\Delta(abcd,abda)=c$ and
$J(abcd,abda)=d$.

Consider a finite set $S$ with $T$ indexed orders, digit labels
from $V$, and for each $g\in G$ a partial injection $f_g$ on $S$.
A realization of a specified set of elements and arrows is an
injective assignment of words of one common positive length to
those elements, preserving all indexed orders and labels and
satisfying $y=gx$ for each specified arrow of type $g$ from
the element assigned $x$ to the element assigned $y$.
The other arrows place no restrictions on this realization.
We impose two conditions.
\begin{enumerate}
\item\label{cond:quad}
Every subset of at most five elements has a realization with
no arrows specified.
\item\label{cond:map}
For each $g$, any one or two arrows of $f_g$ have a realization on
the union of their sources and targets, with those arrows specified.
\end{enumerate}
The length of the realizing words may vary from test to test.
For distinct $x,y\in S$, condition~\ref{cond:quad} on $\{x,y\}$
lets us define $\Delta(x,y)$ and $J(x,y)$ by the comparison rule.
Every realization of a larger test containing both elements gives
the same two readings, since their comparisons are fixed. The
position of the first disagreement may vary.

These are finite tests because of the bounded number of elements
in each. They are effective as well. For given orders, digit labels and specified arrows,
try the digits of the at most five words one place at a time,
retaining the first digits, the previous digits, the parity,
and, for each pair of words and each pairing, the two symbols
at the first discrepancy once it occurs. Their index is not stored. Check arrows at each step
by the displayed digit rule. Finish by testing the appropriate
padding, distinctness and order requirements. Existence of an
accepting path of positive length in this finite state space
decides the test. In particular, one can enumerate the finite list
of failing orders, labels and specified arrows without a bound on
the word length as input.

\begin{samepage}
\begin{theorem}\label{thm:integergap}
Let $\epsilon=10^{-60}$ and $h\ge1$. If a system on $S$ satisfies
the two conditions above and $1.8\cdot4^h\le |S|\le 2.2\cdot4^h$, then
\[
             |S\setminus\dom f_g|>\epsilon |S|
             \quad\text{for some }g\in G.
\]
On the $4^h$ elements of $\mathcal W_h$ the two conditions hold with
$f_g(x)=gx$ for all $g\in G$ and all $x\in\mathcal W_h$.
\end{theorem}
\end{samepage}

\begin{proof}
Suppose, to the contrary, that $N=|S|$ is in the stated interval
and each domain omits at most $\epsilon N$ elements. We first
recover digits and verify that the arrows transform the recovered
digits correctly whenever the relevant branches have enough
elements. We then show that the exceptional branches have small
total measure, uniformly in $h$.

\paragraph{Reading the partitions.}
We assign digits $a_1(x),\ldots,a_{h+1}(x)$ to each $x\in S$.
Write $P_i(x)=a_1(x)\cdots a_i(x)$, with $P_0(x)$ the empty word.
For every prefix $v$ put $C_v=\{x\in S:P_{|v|}(x)=v\}$.
We regard $C_v$ as a node at depth $|v|$. When $|v|\le h$ its
four children $C_{va}$, $a\in V$, partition it according to
the next digit, with empty parts allowed. We do not claim that the
assigned words are distinct or give a realization of $S$.

Take $a_1(x)$ to be the given label. Suppose $1\le i\le h$ and
the first $i$ digits have been assigned. At a node of depth $i-1$,
suppose all four children are nonempty, and the same held at each
ancestor. For each $x$ in the node, choose a partner $y$ in another
child and set $a_{i+1}(x)=J(x,y)$. If this gives $*$, use the digit
$00$ instead. We will see that this can happen only for a singleton
child. Where the four-child condition fails, fill in all later
digits by $00$.

We verify the following assertions whenever the split and
each preceding split along the path have four nonempty parts.
For any pair in distinct children the disagreements
$\Delta(x,y),\Delta(y,x)$ are their two digits $a_i(x),a_i(y)$.
The readings of $J$ are independent of the choice of partner,
and $*$ is impossible on a child containing at least two elements.
For $i=1$ this follows from the digit labels, using a third word
to compare two choices or a second element of the child.
For the induction, let $C$ be one child of the current split,
of digit $a$. Take two witnesses $u,v$ of two other digits
$b,c$, all three digits distinct. For any choice of at most three elements
$x,y,z\in C$, take a realization of those elements and $u,v$
using condition~\ref{cond:quad}. Each of $x,y,z$ branches
from $u,v$ at the first disagreement of $u,v$, with digit $a$.
Indeed, if one of $x,u,v$ were separated earlier than the other
two, the two closer words would have identical disagreement
digit against it, contrary to the induction assertion.
The same applies to $y,z$. Thus the digits immediately
after that split on $x,y,z$ are their prescribed readings
against $u$, without padding when $C$ has at least two elements.
If these digits differ on $x,y$, they are precisely
$\Delta(x,y),\Delta(y,x)$. If both $y$ and $z$ differ from $x$ at that
next digit, the readings $J(x,y),J(x,z)$ agree. If $z$ agrees
with $x$ at that digit while $y$ differs, $J(x,y)$ cannot
be padding. This proves all the assertions by induction. The two additional
elements $u,v$ allow us to use the same split for all three words
in $C$ without naming any earlier levels in the test. Figure~\ref{fig:five}
shows the case in which two of the three next digits agree.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=1cm,y=.88cm,every node/.style={font=\small}]
 \coordinate (P) at (0,2.8);
 \coordinate (C) at (-1.65,1.48);
 \draw[thick] (P)--node[above left] {$a$}(C)
       (P)--node[right] {$b$}(.48,1.48)
       (P)--node[above right] {$c$}(2.18,1.48);
 \fill (P) circle(1.7pt) node[above] {first split of $u,v$};
 \fill (C) circle(1.7pt) node[left] {$C$};
 \draw[thick] (C)--node[left] {$p$}(-2.67,.32)
              (C)--node[right] {$q$}(-.63,.32);
 \draw[densely dashed] (-2.67,.32)--(-3.15,-.45)
           (-2.67,.32)--(-2.19,-.45)
           (-.63,.32)--(-.63,-.45)
           (.48,1.48)--(.48,-.45) (2.18,1.48)--(2.18,-.45);
 \foreach \xx/\word in {-3.15/x,-2.19/z,-.63/y,.48/u,2.18/v}{
    \fill (\xx,-.45) circle(1.5pt) node[below] {$\word$};
 }
 \draw[black!40] (3,2.72)--(3,-.57);
 \node[anchor=west,align=left] at (3.42,1.14) {%
  $a,b,c$ are distinct\\[4pt]
  $J(x,u)=J(z,u)=p$\\[4pt]
  $J(y,u)=q\ne p$\\[4pt]
  $\Delta(x,y)=p$,\quad $\Delta(y,x)=q$\\[4pt]
  $J(x,y)\ne *$};
\end{tikzpicture}
\caption{A five-element test in the proof of Theorem~\ref{thm:integergap}.
The two elements $u,v$ locate a common split for $x,y,z$ in a
realization. Solid edges specify a single digit. Dashed lines
stand for the remaining suffixes. Here $x$ and $z$ agree at the next
digit, so the word assigned to $x$ must continue past that digit.}
\label{fig:five}
\end{figure}

For $x\in\dom f_g$, write $f_gx=f_g(x)$. By the test on
one arrow, $a_1(f_gx)=A_g a_1(x)+c_g$.
For distinct $x,y\in\dom f_g$ with images $f_gx,f_gy$,
condition~\ref{cond:map} gives
\[
      J(f_gx,f_gy)=A_g J(x,y)+B_g \Delta(x,y)
\]
when there is no padding, and padding occurs on the two sides
simultaneously. Indeed in a realization of this test the two
words and the two transformed words first disagree at the same
digit. Thus the formula applies at each split used to assign a new
digit, even if the realizations used in different tests have different
lengths.

\paragraph{Prefix counts and stopping at a first violation.}
Below a node with an empty child the remaining digits need no longer describe the given comparisons.
We will stop comparing paths at the first substantial discrepancy
in any of the four children. This is the reason for including
siblings in the maximum below.
For each $0\le i\le h+1$ and each $w\in \mathcal W_i$ let
\[
          p_i(w)=4^i\frac{|C_w|}{N}.
\]
Thus $p_i(w)$ is the size of this part divided by the average part
size $N/4^i$. In particular $p_0=1$ and $\mathbb E p_i=1$ for
every $i$. Under uniform measure on words of length $j$
the functions $p_i$, $i\le j$, evaluated at prefixes, are
conditional means of $p_j$. Thus for a prescribed prefix $v$,
$p_{|v|}(v)$ is the average of $p_j$ over all length-$j$ words
starting with $v$. We call this set of words the cylinder of $v$. Write $w_{<i}$ for the prefix
of length $i-1$. Put $b=1/4$, $Z_0=0$ and define
\[
 Z_j(w)=\max_{\substack{1\le i\le j\\a\in V}}
                     |p_i(w_{<i}a)-1|,
 \qquad F_j(w)=\min(b,Z_j(w)).
\]
Thus we follow the prefixes of $w$ and at each step inspect
all four children of the previous prefix. The maximum records
the largest deviation seen so far, and $F_j$ truncates it at $b$.
A function at an earlier level is evaluated at the corresponding
prefix of $w$. All expectations are over uniform words, regardless
of their multiplicities in $S$.

We need two elementary maximal estimates. For any nonnegative
function $Y$ on words, let $Y_i$ be its conditional means on
prefixes of length $i$. Then
\[
 \Pr\{\max_{i\le j,\ a\in V}Y_i(w_{<i}a)>c\}
                     \le 4\mathbb E Y/c \qquad(c>0),
\]
where $i$ starts at $1$. In fact the parent mean must exceed
$c/4$, and the first such parent cylinders are disjoint. Their
total probability is bounded by summing their integrals of $Y$.
In particular, applying this to $Y=|p_j-1|$ and using the
triangle inequality for the conditional means gives
\[
             \Pr\{Z_j>c\}\le 4\mathbb E|p_j-1|/c .
\]
Also, for $\mathcal B_i=\{Z_i\ge b\}$ and $i\le j$,
\begin{equation}\label{eq:massbad}
      \mathbb E[p_j\mathbf1_{\mathcal B_i}]
                              \le (1+b)\Pr(\mathcal B_i).
\end{equation}
Indeed the first violation of the sibling condition occurs
on whole parent cylinders, and on those parents the density is
at most $1+b$.

\paragraph{Matching two paths.}
Fix $g\in G$. Call the elements of $\dom f_g$ matched sources
and those of $\im f_g$ matched targets. For $v\in \mathcal W_i$ put
\[
 d_i^-(v)=4^i\frac{|C_v\setminus\dom f_g|}{N},
 \qquad d_i^+(v)=4^i\frac{|C_v\setminus\im f_g|}{N}.
\]
Each family has the same averaging property as $p_i$. Their
means are equal by injectivity and at most $\epsilon$ by hypothesis.
Set $\tau=10^{-16}$. For $w$ uniform in $\mathcal W_j$, with probability
at least $1-8\epsilon/\tau$ we have
\[
 d_i^-(w_{<i}a)\le \tau,\qquad
 d_i^+((gw)_{<i}a)\le \tau\qquad(1\le i\le j,\ a\in V).
\]
This uses the maximal estimate twice and uniformity of $gw$.
Call such a pair of paths good for $g$.

On a good pair of paths we claim that $f_g$ matches the
corresponding children exactly on its domain and image.
Specifically, if $1\le i\le j$ and
$Z_{i-1}(w),Z_{i-1}(gw)<b$, then
\begin{equation}\label{eq:fiber}
 f_g(C_v\cap\dom f_g)=C_{gv}\cap\im f_g
             \quad\text{for all }v=w_{<i}a,\quad a\in V .
\end{equation}
At $i=1$ this follows from the test on a single arrow and
invertibility of the first-digit map. To advance from $i$ to $i+1$, both maxima through
$i$ must be below $b$. All four children at that step then
have density at least $1-b>\tau$, so they contain matched
elements on both sides.
Each child has at least two elements, since
$(1-b)N/4^i\ge (3/4)\cdot 1.8>1$ for $i\le h$.
For each matched element in the continuing child, take a
matched partner in another child. The induction assertion
places their images in the two corresponding distinct
children. The formula for $J$ therefore gives precisely the
next digit of the image, without padding. This proves the forward inclusion in \eqref{eq:fiber}
at level $i+1$. Conversely, a target there in the image of $f_g$
has its preimage in the correct parent by \eqref{eq:fiber} at
level $i$. The child-digit rule is a bijection, so that preimage
belongs to the required child.

By \eqref{eq:fiber} we have
$p_i(v)-d_i^-(v)=p_i(gv)-d_i^+(gv)$ for all four children
in the comparison. Both subtracted quantities lie in $[0,\tau]$,
so $|p_i(v)-p_i(gv)|\le \tau$. Thus
$|F_j(w)-F_j(gw)|\le \tau$ on good paths. Indeed, the two maxima
differ by at most $\tau$ until and including the first step at
which either reaches $b$, or throughout if neither does. In the
former case both truncated maxima then lie in $[b-\tau,b]$ and
stay there at all subsequent levels.
Lemma~\ref{lem:fourier} gives
\[
       \Var F_j \le
       4000(\tau^2+8\epsilon/\tau)<10^{-27}.
\]

\paragraph{No accumulation with depth.}
Small variance of $F_j$ alone would allow it to be close to $b$
almost everywhere. A second application of Lemma~\ref{lem:fourier},
to the density at the new level, rules out this possibility.
We show inductively that $\mathbb E F_j\le 1/8$ for every
$j\le h+1$. At level zero $F_0=0$ identically, so both the mean and
the variance are zero. If the mean bound holds at $j-1$, then on
$\mathcal B_{j-1}$ we have $F_{j-1}=1/4$, at least $1/8$ above
the mean. Chebyshev's inequality gives
$\Pr(\mathcal B_{j-1})\le 64\Var F_{j-1}<10^{-25}$. Outside this set $p_j\le5$
since a child has at most four times the density of its parent.
Write $L=\min(6,p_j)$. For each $g$,
$|L(w)-L(gw)|\le \tau$ unless the pair of paths fails the preceding
test on $d_i^\pm$ or one of $w,gw$ has its length-$(j-1)$ prefix
in $\mathcal B_{j-1}$. Hence
\[
 \Var L\le
  4000\big(\tau^2+36(2\cdot10^{-25}+8\epsilon/\tau)\big)<10^{-18}.
\]
By \eqref{eq:massbad}, $\mathbb E(p_j-L)<2\cdot10^{-25}$.
Since $1-\mathbb E L=\mathbb E(p_j-L)$ and
$\mathbb E|L-\mathbb E L|\le\sqrt{\Var L}$, it follows that
\[
 \mathbb E|p_j-1|\le\sqrt{\Var L}
                         +2\mathbb E(p_j-L)<2\cdot10^{-9}.
\]
The maximal estimate at $c=1/16$ gives
$\mathbb E F_j\le 1/16+(1/4)\cdot64\cdot2\cdot10^{-9}<1/8$,
closing the induction. The error at each step was estimated
afresh by a uniform variance bound.

At $j=h+1$ every $p_j$ is zero or at least $4/2.2$ by
integrality. In either case $|p_j-1|\ge 9/11$, contradicting
the last estimate on
$\mathbb E|p_j-1|$. The assertion for $\mathcal W_h$ follows from
the definition of the tests.
\end{proof}

\section{Blocks recognized by classical patterns}\label{sec:blocks}

The construction will use blocks twice. In the colored class a
recognizable block will witness a connection between two orders.
Later the internal pattern of a block will indicate the color of
a point. In each application we need to read the information by
choosing a bounded number of points. The chosen points must remain
a witness when arbitrary other points are inserted.

\subsection{Inflations and their forbidden patterns}

The \emph{plot} of $\pi\in S_n$ consists of the points
$(i,\pi(i))$, $1\le i\le n$. The horizontal coordinate gives the
position and the vertical coordinate gives the value. Restricting
to some points and replacing each coordinate by its rank among those
retained gives their pattern. An \emph{interval}
of a permutation consists of consecutive positions whose values
are also consecutive. A permutation is \emph{simple} if it has
no interval of size strictly between one and its length.
An \emph{inflation} $\sigma[\beta_1,\ldots,\beta_m]$ of
$\sigma\in S_m$ replaces its points by nonempty intervals called
\emph{blocks}, with internal patterns $\beta_i$ in position order.
Comparisons between distinct blocks are prescribed by $\sigma$,
which we call the \emph{skeleton}. For instance,
$21[12,21]=3421$. We allow an empty skeleton with no blocks.

Fix a permutation $\alpha$ of length $h\ge2$ and put
$X=\Av(\alpha)$. For a finite class $Y$ containing the singleton,
write $X[Y]$ for the set of inflations of members of $X$ by
nonempty blocks in $Y$. This is a class, since restriction to
a subset of the plot restricts the nonempty surviving blocks
and takes a pattern of the skeleton. Brignall's theorem on wreath
products~\cite[Theorems~1.1 and~5.3]{Brignall} implies that $X[Y]$
is finitely based. For finite $Y$ we give a direct proof with an
explicit bound on the lengths of the forbidden patterns.

\begin{lemma}\label{lem:finiteinfl}
Let $M$ be a positive integer bounding the lengths in $Y$, and let
$h=|\alpha|$. Then $X[Y]$ is defined by excluding all permutations outside it
of length at most $\Lambda(h,M)=h+\binom h2(M-1)$.
\end{lemma}
\begin{proof}
Partition an input successively from the left, always taking the longest
interval of the original input starting at the next unused position and
having pattern in $Y$. An interval of pattern in $Y$ cannot contain
the starting positions of two different greedy blocks. Indeed, from
any such interval, cut away in order the greedy blocks preceding
the first of the two starts. At each step the remaining interval
begins at or after the start of the block being cut away and ends
strictly after that block. If it contained that block the two would
start together, contradicting the greedy choice. Thus,
if they intersect, they overlap without containment, and the
remaining suffix is still an interval of the original permutation.
This holds because the two intersecting intervals also overlap without
containment in the value order, so their difference has consecutive
values. By heredity the suffix still has pattern in $Y$. The interval
left at the first of the two starts would contradict greediness.

Contracting each greedy block to a point gives a skeleton. If the
input is outside $X[Y]$, this skeleton contains $\alpha$. Keep the
first points of the $h$ blocks of one such occurrence. For each pair of starts, begin
with the two points and repeatedly add a point of the input lying
between currently selected positions or between currently selected
values, until the set is an interval or has size $M+1$. Each added
point is compulsory in any interval containing the pair, even in the
restriction to all retained points from these procedures. If we stopped
at an interval, its pattern is outside $Y$ by the first paragraph.
Otherwise its size alone excludes any containing interval from $Y$.
Thus the $h$ starts lie in distinct blocks in every decomposition
of the retained pattern into blocks from $Y$. Its skeleton would
contain $\alpha$, so the retained pattern is outside $X[Y]$.

Each pair starts with two of the $h$ points already retained and
ends with at most $M+1$ points. It adds at most $M-1$ new points,
including none when $M=1$. Taking the union over all pairs gives
the stated bound $h+\binom h2(M-1)$.
\end{proof}

The bound is sharp for $h=2$. Take $\alpha=21$ and let $Y$ contain
all permutations of length at most $M$ and no others. The decreasing
permutation of length $M+1$ would need at least two blocks, but
points in different blocks of an increasing skeleton form an increasing
pair. Every proper pattern lies in $Y$, so this permutation is a basis
element of length $M+1=\Lambda(2,M)$.

\paragraph{Using simplicity.}
If a simple pattern containing $\alpha$ occurs in an inflation
in $X[Y]$, then the occurrence lies in a single block of
\emph{every} representation. Indeed, the points taken from a block
form an interval in the selected pattern. A simple occurrence
spanning several blocks would take just one point from each
block that it meets, putting $\alpha$ in the skeleton. A related
use of simple permutations containing a common pattern occurs
in Garrabrant and Pak's encoding of automata
\cite[\S\S4.2 and 7.4 of the preprint]{GP}. Their main lemma
encodes a path count modulo two in the difference of two avoidance
counts. We will need an exponential comparison within a single
class. For this purpose, the number of different blocks carrying
the same information is important.

\subsection{A family of simple patterns}

Let $I$ be a fixed nonempty finite set of colors. A \emph{gridding}
of a permutation is a division of its positions into consecutive
strips called columns, and of its values into consecutive strips
called rows. Empty strips are permitted. A \emph{cell} consists of
the points belonging to a specified column and row. We number
columns from left to right and rows from bottom to top. A
\emph{gridded permutation} retains the cuts. Different choices
of cuts can give the same underlying permutation.

Choose an arbitrarily large multiple $d$ of $20$, at least $h$, with
$2^{d-2}\ge|I|$. For each $i\in I$ take a different vector
of $d-2$ signs. Use a $d$ by $d$ array of signs. Each cell may be empty. In every column assign rows $2,\ldots,d-1$, from
bottom to top, the signs of vector $i$. In column one, assign
rows $1,d$ the signs $-,+$, respectively. In column $d$ take
$+,-$ there. For the other columns use the choice
of column one. Read from left to right, the values in a cell must
be increasing for $+$ and decreasing for $-$. Denote the class of all permutations admitting this gridding
by $U_i$.

To distinguish the colors we use simple patterns called
\emph{tags}. We will force a tag to meet every row in any permitted
gridding, so that it determines the signs in the interior rows.

Let $L$ be an integer so large that every division of $L$ successive
copies of a word into at most $d$ consecutive pieces has one piece
containing at least $d(d-1)+2$ entire consecutive copies. We take
$L=d(d(d-1)+3)+d$. Indeed at most $d-1$ copies can be broken by cuts.
To form a tag, use one column and a word $W^L$ consisting of $L$
copies of a permutation $W$ of $[d]$. The letters give the rows of the
points in position order. In row $r$ use the values
$(r-1)L+1,\ldots,rL$ in increasing or decreasing order according
to the sign of its cell. This gives a permutation of length $dL$.
For color $i$ we use the following finite set $\mathcal T_i$ of tags.
\begin{itemize}
\item For each possible first letter choose such a word $W$ with that
first letter, last letter in $[2,d-1]$, and no consecutive letters
differing by one. Use the signs of column one.
\item For each possible last letter choose $W$ with that last letter,
first letter in $[2,d-1]$, and the same nonadjacency condition. Use the
signs of column $d$.
\end{itemize}
For the first choice, walk cyclically modulo $d$ in steps of $d/2-1$
or its negative. The step is coprime to $d$, and of the two possible
last letters at least one is interior, since they differ by two modulo
$d$. Reversing such words gives the second choice.

The \emph{span} of a nonempty set on either axis is the closed
interval from the least to the greatest of its coordinates on
that axis.

\begin{lemma}\label{lem:tag}
Each tag is simple and contains $\alpha$. If a tag of color $i$ occurs
in a member of $U_j$, then $i=j$ and the occurrence meets all $d$
rows in \emph{every} such gridding. In particular the value spans of
any two tag occurrences in one member of $U_j$ overlap.
\end{lemma}
\begin{proof}
A segment of fewer than $d$ positions uses any row at most once.
If it is an interval of size at least two it must use just two
successive rows, since any intermediate row would contribute
all $L$ entries. The only candidate pair has the largest value
of the lower row and the smallest of the higher. These are either
in the first and last repetitions, far apart, or in the same
repetition on nonadjacent letters. Both possibilities fail.

A segment of at least $d$ positions uses all rows. To be an
interval it must include all occurrences of every interior row.
For a first-column tag, its last letter is interior so the segment
reaches the end. If it omits the first point, that point must
be on row $1$ or $d$. It is then the highest of row $1$ or
the lowest of row $d$, strictly between retained values.
This is impossible. The opposite endpoint check for the last-column
tags follows by reversing the positions and all signs.
Since $d\ge h$ and $L\ge h$, the tag contains $\alpha$ by
taking one suitable row in each of $h$ successive repetitions.

Consider a tag in a gridding for $U_j$. In one column of that
gridding there are at least $d(d-1)+2$ consecutive full repetitions.
For each original row of the tag the sequence of target rows
over these repetitions is weakly monotone and hence changes at
most $d-1$ times. Thus two consecutive full repetitions have
exactly the same assignments. Two original rows cannot then share
one target row, since their interleaved pairs are separated in
value and the target cell is monotone. The assignments are therefore
the order-preserving bijection of the rows. The signs are prescribed
by the pairs, forcing $i=j$. Crossing all rows forces a common
intersection of the value spans, as asserted.
\end{proof}

Call a block in $U_i$ \emph{recognized} if its first and last positions
are each used by a tag of color $i$, possibly two different tags.
Here and below blocks are nonempty.

\subsection{Counting the possible blocks}

For each fixed $d$, Bevan's theorem~\cite[Theorem~3.6]{Bevan}
gives the proper growth rate $d^2$ of $U_i$. The graph with one vertex per strip and an edge per allowed
cell is the complete bipartite graph $K_{d,d}$, with spectral
radius $d$. The exact count with prescribed
cell sizes below is the row and column multinomial product
of Bevan~\cite[Lemma~3.1]{Bevan} and Albert and
Vatter~\cite[Proposition~2 of the preprint]{AV}.
For concentration of the cell sizes of gridded permutations
on a fixed connected grid see Alshammari and Bevan~\cite[Theorem~3.8]{AB}.
Here we need estimates for permutations after the cuts have
been forgotten, including a bound on the sum over all lengths
as $d$ increases.

The estimates are independent of the signs. All constants
in bounds at fixed $d$ may depend on $d$, as indicated by
a subscript in $O_d$ and $\Omega_d$. The latter denotes a lower
bound up to a positive constant. Put $R=d^{-2}$.
Write $a_j(i)$ for the number of length-$j$ members of $U_i$,
and $c_j(i)$ for the number that are recognized.

We shall use the fact that the two powers $r,s$ below differ
by only $O(d)$ while both are asymptotic to $d^2/2$.

\begin{lemma}\label{lem:tagcounts}
For $r=(d-1)(d-4)/2$ and $s=(d^2-1)/2$, the following estimates hold.
\begin{align*}
 &\sup_i\sum_{j\ge1}a_j(i)R^j=o(1) &&(d\to\infty),\\
 &a_j(i)R^j=O_d(j^{-r}),\qquad
   (a_j(i)-c_j(i))R^j=O_d(e^{-\kappa_d j})
            &&(j\to\infty),\\
 &c_j(i)R^j\ge C_d j^{-s}
            &&(j\text{ sufficiently large},\ d^2\mid j),
\end{align*}
where $\kappa_d,C_d>0$.
\end{lemma}
\begin{proof}
Let $m_{uv}$ be the number of points in row $u$ and column $v$,
and let $j=\sum_{u,v}m_{uv}$. Reading a row in increasing value
order and recording the column of each point gives its \emph{row
word}. Reading a column in position order and recording the row
of each point gives its \emph{column word}. Let $P(m)$
be the probability of these counts when row lengths are prescribed
by the row sums and the column labels are drawn independently
and uniformly on each row. Define $Q(m)$ similarly with the two
sides exchanged. With $m_{u\cdot}$ and $m_{\cdot v}$ denoting the margins, the
number of gridded permutations with these counts, multiplied by
$R^j$, is
\[
 d^{-2j}
 \prod_{u=1}^d\frac{m_{u\cdot}!}{\prod_v m_{uv}!}
 \prod_{v=1}^d\frac{m_{\cdot v}!}{\prod_u m_{uv}!}
       =P(m)Q(m).
\]
Indeed the words specify the positions and values in each cell,
and the sign matches them uniquely by rank or reverse rank.
Counting griddings is an upper bound when the cuts are forgotten.

\paragraph{Summing over all lengths.}
For the first estimate, the Cauchy--Schwarz bound on the sum over
matrices of a given total is $\sum P(m)^2$ by transposition. Let $p_d(t)$ be the probability that two independent uniform words
of length $t$ on $d$ letters have the same letter counts. This
is the sum of squares of the multinomial probabilities. By
independence across the $d$ rows,
\[
 \sum_{j\ge0} z^j\sum_{\sum m=j} P(m)^2
       =\left(\sum_{t\ge0}p_d(t)z^t\right)^d.
\]
We have $\sum_{t\ge1} t p_d(t)=O(1/d)$. In fact $p_d(t)\le t!/d^t$
by the largest point probability. Up to $t=d/2$ this sums with
the indicated weight to $O(1/d)$ by geometric decay.
Lumping the letters into ten equiprobable types gives
$p_d(t)\le p_{10}(t)\le C(t+1)^{-9/2}$ by Stirling's bounds on the
largest multinomial point probability. This bounds the remaining
sum. Thus the derivative on the right at $1$ is $O(1)$, and the
tail $j\ge d$ of the gridded sum is $O(1/d)$. For $j<d$ we may
instead use $a_j(i)\le j!$, giving $o(1)$ as claimed.

\paragraph{Upper bounds at fixed width.}
Prescribe all row and column
lengths. There are at most $(j+1)^{2(d-1)}$ choices. The normalized
number for each choice is the probability that the two collections
of independent words give compatible cell counts. If any column
length is less than $j/(2d)$ this is exponentially small, by a
binomial lower-tail bound on the number of its labels in the row
words. Here and below, for $Z$ binomial with parameters $j,p$,
applying Markov's inequality to $e^{tZ}$ gives $\Pr(Z\le qj)\le[(1-p+pe^t)e^{-tq}]^j$ for $t<0$.
If $q<p$, the base is below one for $t$ slightly negative, as
its derivative at zero is $p-q$. The same argument with $t>0$
applies to the opposite tail for $q>p$.

If all columns have length at least $j/(2d)$, condition on the row
words. Each of the $d$ independent column words must have a prescribed
vector of letter counts. The probability is $O_d(j^{-(d-1)/2})$ per
column by Stirling's bounds, giving $O_d(j^{-d(d-1)/2})$ in all. This proves the bound with exponent $r$. Furthermore,
in a long first column, conditional on its first letter but before
testing compatibility, the remaining word contains the rest
of the corresponding first-column tag as a subsequence except
with exponentially small probability. It suffices to test disjoint
segments of the fixed tag length for an exact prescribed word.
Each prescribed string has a fixed positive probability, so
the failure probability is at most $(1-c)^{\lfloor c'j\rfloor}$
for some $c,c'>0$ at fixed $d$. The last column works in reverse. Thus failure of recognition with
compatible counts has exponentially small probability in all cases.
Summing over the length choices retains an exponential bound.

\paragraph{A lower bound with fixed cuts.}
Take all strip lengths equal to $j/d$.
Start every cell count at $j/d^2$. Perturb the top left
$(d-1)$ by $(d-1)$ submatrix independently by integers of
absolute value at most $\sqrt j$, and complete the margins.
There are $\Omega_d(j^{(d-1)^2/2})$ choices, with all changes
$O_d(\sqrt j)$. For each row or column the probability of its prescribed letter
counts is at least a positive constant times
$j^{-(d-1)/2}$, by Stirling's bounds. More explicitly, in a word of length
$q=j/d$ with proportions $p_1,\ldots,p_d$ the probability
is bounded below by a constant times
$q^{-(d-1)/2}\exp(-q\sum_i p_i\log(dp_i))$ in this range.
The sum is $O_d(1/j)$ by Taylor expansion at $1/d$, since the
linear terms cancel. Thus $P(m)Q(m)$ is at least
a constant times $j^{-d(d-1)}$. All permutations counted at
these margins are distinct even after forgetting the cuts,
since the equal strip lengths recover them. This gives the
lower estimate with exponent $s$, after removing the exponentially
small contribution from unrecognized permutations.
\end{proof}

\subsection{An effective bound for the number of skeletons}\label{sec:mt}

Here is an elementary form of the Marcus--Tardos argument
and the reduction of Klazar~\cite{MT,Klazar00}. We give
an explicit constant to use in our finite searches.
For a permutation $\alpha$ of size $u\ge2$ let $m(n)$ be the
maximum number of ones in an $n$ by $n$ binary matrix avoiding
its permutation matrix. For containment, select $u$ rows and
$u$ columns in increasing order. In this submatrix we require
a one in each position $(i,\alpha(i))$ and allow extra ones. Choose
$p=2u^2$. Divide a matrix of side $pn$ into blocks of side $p$.
The support matrix of nonempty blocks also avoids the pattern,
by lifting one entry from each selected block. Here a permutation
matrix has its unique one in row $i$ in column $\alpha(i)$, and
the support matrix has a one just for each nonempty block.

In each block row at most $(u-1)\binom pu$ blocks have ones
in at least $u$ different internal rows. Otherwise $u$ blocks
have ones on a common set of $u$ internal rows. In increasing
block-column order choose a one from each on the appropriate
row, giving the forbidden matrix. Similarly bound blocks with
at least $u$ used columns in each block column. All other
blocks have at most $(u-1)^2$ ones. Thus
\[
  m(pn)\le (u-1)^2m(n)+2np^2(u-1)\binom pu .
\]
Dividing by $pn$ makes the coefficient of $m(n)/n$ smaller
than $1/2$. Iteration at powers of $p$, followed by padding
by zeros, gives
$m(n)\le cn$ with, for example,
$c=p(1+4p(u-1)\binom pu)$. To count avoiding permutation
matrices pad to a power of two less than $2n$ and start at
the single occupied square. At each level give, for each
occupied square, the subset of its four children which are
occupied. The children are obtained by halving each side of
the square. At side $2^j$ at most $c2^j$ squares need this
information. Summing over the levels before the last uses
at most $2cn$ such records with $16$ choices each. In
particular $K=16^{2c}$ bounds $|\Av(\alpha)\cap S_n|^{1/n}$.
Write $K(u)=16^{2c}$ for this integer. The number of records
can vary, but the occupied sets determine the number needed
at the next step, so unused places may be padded at the end.

\section{A colored permutation class with two growth bounds}
\label{sec:encodegap}

A colored permutation gives every point a color in a fixed finite
set $I$. An occurrence of a colored pattern must match the colors
exactly, as well as the two orders. Avoiding a list of colored
patterns gives a class of colored permutations. Distinct colorings
of the same permutation count separately.

\begin{proposition}\label{thm:coloredgap}
There are an alphabet $I$, a finite list of colored patterns defining
a class $\mathcal F$, a positive integer $P_0$ and real numbers
$0<u<v$ with the following properties. Put $m_h=P_0\,4^h$, and
write $b_j$ for the number of members of $\mathcal F$ of length $j$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For each $h\ge1$ there are at least $v^{m_h}$
members of length $m_h$ in which each color occurs $m_h/|I|$ times.
\item We have $\limsup_{h\to\infty} b_{2m_h}^{1/(2m_h)}\le u$.
\item\label{it:finite} The sequence $b_j$ is exponentially bounded.
\end{enumerate}
\end{proposition}

We first describe the examples giving the lower bound. Their
description uses auxiliary orders and groupings. We then give
finite pattern tests which every example passes. The main task
will be to bound the number of all permutations passing the tests,
including those which no longer have the specified groupings.

\subsection{Representing several orders}

Use the $T=48$ indexed orders and the ten maps of
Section~\ref{sec:dyadic}. Divide the positions into consecutive
strips $L_1,\ldots,L_T$ and the values into consecutive strips
$R_1,\ldots,R_T$, listed in increasing order on their respective
axes. A strip may be empty. The strips are the vertices of a
bipartite graph $\Gamma$ in which we allow parallel edges.
\begin{itemize}
\item For each pair $(L_i,R_j)$ include one \emph{identity edge}.
\item For each $g\in G$ and each $i$ include one further edge of
type $g$ between $L_i$ and $R_i$.
\end{itemize}
We distinguish all the edges, including the edge for the identity
matrix in $G$ and the identity edge with the same endpoints.
Each vertex has degree $D=T+|G|=58$, so there are $TD$ edges.
The color of a point is a pair $(e,a)$ with $e$ an edge and
$a\in V$ its digit label. Thus $|I|=4TD$. The endpoints of $e$ specify
the strips containing the position and value of the point.

Here is the arrangement for the examples of length $m_h$. In
each of $L_i$ and $R_i$, put one group of coordinates for each
word $x\in \mathcal W_h$, in the $i$th order on the words. Each group consists of consecutive coordinates. An edge $e$
from $L_i$ to $R_j$ specifies a bijection $\phi_e$ on $\mathcal W_h$.
Use $\phi_e(x)=x$ for an identity edge and $\phi_e(x)=gx$
for an edge of type $g$. For each pair $(e,x)$, place a block
of points between the group of $x$ in $L_i$ and the group of
$\phi_e(x)$ in $R_j$. We call this pair a \emph{connection}.
All points on this connection have color $(e,x_1)$.
The $D$ blocks at any group can be interleaved. Thus a block
is an interval after restriction to its edge, even though other
edges can separate its points in the full permutation.

\subsection{A common pattern avoided by the skeletons}

Fix $e$ from $L_i$ to $R_j$ and retain one point from each
connection $(e,x)$. Write $r_i(x)$ for the rank of $x$ in the
$i$th order on $\mathcal W_h$. The resulting permutation $\sigma_e$
satisfies
\[
             \sigma_e(r_i(x))=r_j(\phi_e(x)).
\]
This is the skeleton of the permutation obtained by restricting
to $e$. We need one pattern absent from all these skeletons,
independently of $e$ and $h$.

\begin{lemma}\label{lem:skelalpha}
The permutation $\alpha\in S_{256}$ defined by
\[
     \alpha(16r+c+1)=16c+r+1\qquad(0\le r,c<16)
\]
occurs in none of the permutations $\sigma_e$.
\end{lemma}
\begin{proof}
On every set of at most $16$ consecutive positions of $\alpha$
the values are pairwise nonconsecutive. Indeed two positions
in the same row $r$ give values differing by a multiple of $16$.
For positions in different rows at distance at most $15$,
the rows are successive and the column $c$ strictly decreases
from the first position to the second, giving a difference of
at least $15$ in absolute value. The same statement holds with
values and positions exchanged, since $\alpha=\alpha^{-1}$.

Suppose we have chosen $256$ words witnessing $\alpha$. A common
digit prefix at the source corresponds to a common digit prefix
of the same length at the target, by \eqref{eq:action}. In either
order, the selected words with a given prefix are consecutive
if the prefix ends at a symbol boundary. Otherwise they form
a union of at most four intervals of that order, since we can
fix the next digit to complete the symbol. This remains true
after restriction to the selected words.

If the two orders use the same pairing of digits, take a longest
prefix of complete symbols containing at least two selected
words. The next symbol has at most $16$ possibilities at this
depth, since padding positions are fixed. Thus the prefix contains
between two and $16$ selected words and is consecutive in both
orders, a contradiction.

If the pairings differ, take a longest digit prefix containing
at least five selected words. Each of its four children contains
at most four, so it contains between five and $16$ selected words.
It ends at a symbol boundary in one of the two orders, and
therefore gives consecutive ranks there. In the other order its
ranks form at most four intervals, one of which contains two
consecutive ranks. This again contradicts the property of $\alpha$.
\end{proof}

Put $X=\Av(\alpha)$, $K=K(256)$ as in Section~\ref{sec:mt}.
We have $|X\cap S_j|\le K^j$ for every $j$.

For the moment we need just one kind of block. Use
Section~\ref{sec:blocks} with a one-element set of block colors
and denote its grid class by $U$. The colors on the points of
$\mathcal F$ are separate from this choice. Use the $\alpha$ of
Lemma~\ref{lem:skelalpha}, a sufficiently
large multiple $d$ of $20$, and the required repeat length $L$.
Put
\[
              Y=\{\beta\in U:|\beta|\le M\},
\]
where $M$ is a sufficiently large multiple of $d^2$.
All numbers here are fixed before any growth limits are taken.

Recall from Lemma~\ref{lem:tag} that the tags are simple and
contain $\alpha$. In a decomposition of a member of $X[Y]$
into its blocks, every occurrence of a tag belongs to one
block. Otherwise simplicity would give an occurrence on distinct
blocks, and then $\alpha$ would occur in the skeleton. The
value spans of any two tag occurrences of a block overlap,
as both meet all rows of one gridding. This holds for
\emph{any} chosen decomposition into $Y$-blocks over $X$.

\subsection{The fixed colored exclusions}

We now define the class $\mathcal F$ by tests on arbitrary colored
permutations. No words or groups are given in these tests. The
\emph{projection onto $e$} retains just the points whose first
color coordinate is $e$, replacing their positions and values by
their ranks among the retained points. We use these ranks to test
for patterns within the projection. For comparisons between
projections we always use the \emph{original} positions and
values. In particular, when we compare two spans, their
endpoints are coordinates in the original plot.

Each failure below is witnessed by boundedly many colored points
and depends only on their relative orders. We exclude all colored
patterns on those points exhibiting the failure. Where several
occurrences can share points, we include every identification
consistent with the stated conditions. For example, intersection
of two closed spans is determined by the order of their endpoints.
It persists when further points are inserted.

\paragraph{Strips and projections.}
For $i<j$ require every position in $L_i$ to precede every position
in $L_j$, and every value in $R_i$ to be smaller than every value
in $R_j$. These are tests on pairs, since colors determine the strip
indices. Require each edge projection, ignoring the digits, to lie
in $X[Y]$. Lemma~\ref{lem:finiteinfl} gives a finite forbidden list
for this condition. Read the digits on this edge in position order.
Require at most $24$ runs, where a run is a maximal consecutive
string of equal digits in this sequence. Equivalently, prohibit
a subsequence of length $25$ in which successive digits differ.
Such a subsequence uses at least $25$ runs, and one can select
a point from each of any $25$ successive runs.

\paragraph{Witnesses for a block.}
A \emph{witness} on an edge $e$ is the union of two tag
occurrences on that edge, possibly coincident, whose value spans
intersect. All its points must have the same digit label.
In any decomposition of the projection onto $e$ in $X[Y]$ the
two tags belong to one block. Two witnesses on $e$ belong to
the same block if and only if their value spans intersect.
Indeed different blocks have disjoint value spans, and any
two tags within a block meet all its rows by Lemma~\ref{lem:tag}.
We say two witnesses on $e$ \emph{agree} when their value spans
intersect. This tests the identity of a block even if the selected
points differ. The two digit labels need not agree.

\paragraph{Overlaps within a strip.}
For a position strip use position spans, and for a value strip use
value spans. Consider a chain of at most $D+1$ witnesses on
edges incident to the strip, in which successive spans intersect
on this axis. Exclude such a chain if the first and last witnesses
are on the same edge but do not agree.

A \emph{full list} at a strip is a choice of one witness on each
of its $D$ incident edges such that the intersection graph of their
spans on this axis is connected. Its vertices are the chosen
witnesses, with two adjacent if their spans intersect. Disconnected
choices impose no condition in the tests on full lists.

Fix one incident identity
edge as a reference at each strip. We distinguish two lists at
the same strip if their reference witnesses do not agree. In that
case the reference witnesses belong to different blocks on the
same edge, so their spans are disjoint on both axes. Use the
order of these spans on the strip to compare the lists.

\paragraph{Identity edges.}
Take a walk of at most six steps along identity edges of $\Gamma$
that starts and ends at the same strip. Repeated vertices and edges
are allowed. Choose a full list at each visit, with agreement
between the witnesses on each traversed edge at the two ends of
the step. Forbid such a choice if the reference witnesses in the
initial and final lists do not agree.

A \emph{tuple} consists of a full list at each of the $2T$ strips,
with the witnesses on each identity edge agreeing at its two ends.
In the examples a tuple will represent one word in all its orders.
We require all witnesses in the position strips of a tuple to have
the same digit label, excluding every tuple with a discrepancy.
Call this digit the label of the tuple. The restriction to position
strips matters. At a value strip the incident edges can come from
words with different first digits.

\paragraph{Finite tests on tuples.}
Consider at most five tuples such that at every strip their
reference witnesses have pairwise disjoint value spans. Read
their $T$ linear orders by comparing the lists at $L_1,\ldots,L_T$. Require these orders and labels to pass
condition~\ref{cond:quad} of Section~\ref{sec:dyadic}.
For the edge of type $g$ from $L_1$ to $R_1$, record an arrow
from a tuple $s$ to a tuple $t$ if the witness at $L_1$ in $s$
agrees with the witness at $R_1$ in $t$ on this edge.
For each $g$ also require condition~\ref{cond:map} for
any one or two recorded arrows of type $g$ in such a collection.
We impose the arrow test on the endpoints of those arrows alone.
We require the agreements giving these arrows, irrespective of any other arrows.
A loop may use just one tuple, and a target of one arrow
may be a source of the other.

This completes the list defining $\mathcal F$. In particular,
agreement refers only to two specified overlapping spans. None of the
tests asserts that a list is maximal, that a further witness is absent,
or that selected points are consecutive in the ambient permutation.
The tests involve no choice of a decomposition. We count only the colored permutations.

\subsection{A large family at the first sequence of sizes}

Set $P_0=TDM$, so that $n=m_h=TD M\cdot4^h$. Use the groups and
connections defined above. Replace every connection by $M$
points in a permutation chosen independently from $U\cap S_M$.
Use the first digit of its source word as the digit label
throughout the connection. At each strip and word, interleave
the $D$ incident lists of $M$ points arbitrarily, keeping the
order within each list. For a connection with chosen permutation $\beta$, match
its $k$th position to its $\beta(k)$th value. This specifies
a single colored permutation.

The projection onto edge $e$ is an inflation of $\sigma_e$, so
it belongs to $X[Y]$. Its digits in position order have at most
$24$ runs. Indeed, equal initial paired symbols form a consecutive
segment of the source order, and the initial symbol determines
the first digit. Every witness is
contained in one connection. Witnesses whose spans intersect in a strip
use the same word there, so a chain cannot exhibit two
different connections of the same edge. Every full list in
a strip is based at one word and every identity walk as
in the test keeps that word fixed. The identity edges connect all strips, so a tuple
uses one word throughout. It has the correct label. Tuples
distinguished by their reference blocks represent different
words, and their comparisons and arrows are realized in
$\mathcal W_h$. This proves membership in $\mathcal F$
for \emph{all} choices, including those where few witnesses
happen to overlap.

Each of the $4TD$ colors occurs exactly $M4^{h-1}$
times, since one fourth of the words start with each digit.
To recover the choices, cut each strip into groups of $DM$
successive coordinates. Their order is fixed. Within a group
the first color coordinates record the interleaving, and the $M$
points belonging to one edge recover the permutation on the
corresponding connection. Write $J_h$ for the number of these examples. With
$s=(d^2-1)/2$ we obtain
\begin{align}
 J_h&=
       |U\cap S_M|^{TD4^h}
       \binom{DM}{M,\ldots,M}^{2T4^h},\label{eq:highcount}\\
 \frac{\log J_h}{n}
 &\ge 2\log(dD)- (s+2)\frac{\log M}{M}.
 \label{eq:highlog}
\end{align}
The second inequality holds for $M$ sufficiently large at
fixed $d,D$, by Lemma~\ref{lem:tagcounts} and Stirling's
bounds. In detail the block term contributes at least
$2\log d-s(\log M)/M+O_d(1/M)$. The two interleavings per
group contribute $2\log D$ less a term of size
$((D-1)/D)(\log M)/M+O_D(1/M)$.

\subsection{Extracting a system when most lists are full}

Now take any member of $\mathcal F$ of length $n$. Fix for
each edge a decomposition of its projection in $X[Y]$.
Designate a subset of the blocks as \emph{good}, subject to the following requirements,
where $0<\theta<1/10$.
\begin{itemize}
\item A good block has length in $[(1-\theta)M,M]$ and the
same digit label at every point. Choose one witness in the block.
\item Its span includes at least a fraction $1-4/d$ of the
points of this block on each of the two axes.
\end{itemize}
Call all other blocks \emph{bad}. We will specify the choices in the
counting argument. The same witness is used on both axes of
each good block. A block on edge $e$ contributes one incidence
at each of the two strips joined by $e$. At each strip form the
intersection graph of the chosen witness spans on that axis, with
one vertex for each incidence of a good block. We refer below to
the connected components of these graphs. See Figure~\ref{fig:components}.

No component contains two distinct blocks on the same edge of
$\Gamma$. Otherwise take a shortest path between two such blocks,
minimizing over all repeated edges in the component. Apart from
the repetition at the ends, all edges of $\Gamma$ represented along
this path are distinct. It has at most $D+1$ vertices, contrary
to the test for overlapping spans. Thus each component has size
at most $D$. Call it \emph{full} if its size is $D$ and
\emph{partial} otherwise. A full component gives a full list of
witnesses. Conversely, the tests on a full list use only its $D$
witnesses, regardless of what other witnesses may exist.

\begin{figure}[tb]
\centering
\begin{tikzpicture}[x=.73cm,y=.62cm,every node/.style={font=\small}]
  \foreach \n/\y in {a/3,b/2,c/1}{
   \node at (-.52,\y) {$\n$};
   \draw[black!22] (0,\y)--(14.8,\y);
  }
  \foreach \x/\y/\v in {0.4/3/3.32,2.55/2/5.33,4.8/1/6.5,8.25/3/10.6,9.6/1/14.12}{
    \draw[line width=1pt] (\x,\y)--(\v,\y);
    \fill (\x,\y) circle(2pt) (\v,\y) circle(2pt);
  }
  \draw[dashed,black!60] (7.35,3.63)--(7.35,-.45);
  \draw[|-|] (.4,.27)--(6.5,.27) node[below,midway]{full component};
  \draw[|-|] (8.25,.27)--(14.12,.27) node[below,midway]{partial component};
  \draw[-{Stealth[length=2mm]}] (.15,3.94)--(14.4,3.94) node[midway,above]{order within a strip};
\end{tikzpicture}
\caption{Witness spans at one strip, illustrated with three edges
$a,b,c$ in place of $D$. On the left the spans form a chain, although
they have no common point. In the second component edge $b$ is absent.
After discarding the uncovered points of each block, the right-hand
segment can use only $a$ and $c$.}
\label{fig:components}
\end{figure}

Within a strip the union of the spans in each component is an
interval. These intervals are disjoint, so they order the components.
In particular two full components at a strip are distinguished by
their reference witnesses, and comparison of these witnesses gives
the component order.

Form a graph $\Gamma'$ with these components as vertices. Each
good block joins the two components containing its incidences.
For a given edge of $\Gamma$, agreement of the selected witnesses
at its endpoints means exactly that the two incidences come from
one good block. We used the same witness at both ends of the block,
and different blocks on this edge have disjoint value spans.

Let $A$ be the number of good blocks and $P$ the number of
their incidences in partial components. We claim that there is
a family of $N$ tuples of full components, no two sharing a
component, with
\begin{equation}\label{eq:tuplebound}
               2A-H P\ \le\ 2TD N\ \le\ 2A ,
        \qquad H=D(1+D+D^2+D^3).
\end{equation}
Start at any full component at distance greater than three in
$\Gamma'$ from every partial component. We show that it belongs
to a tuple. At a full component there is exactly one incident block
for each edge of $\Gamma$ at its strip. We can therefore follow a
prescribed walk of at most three steps in $\Gamma$, starting at
this strip, by traversing the corresponding blocks in $\Gamma'$.
All components visited are full.

The identity edges of $\Gamma$ form a complete bipartite graph,
so we can choose a path of at most two identity edges to each
strip, using the empty path at the starting strip. Any two walks
of at most three identity edges from the starting strip to the
same strip lead to the same component. Otherwise reversing the
first and following the second gives a forbidden walk of at most
six steps with different reference blocks at its ends. In
particular, extending one chosen path by an identity edge and
comparing with the chosen path to the other endpoint shows that
all required agreements hold.

Two resulting tuples sharing a component coincide, by uniqueness
of the incident block on each identity edge and connectedness of
the identity edges. Keep one copy of each tuple. There are at most
$P$ partial components. Since $\Gamma'$ has maximum degree at most $D$,
at most $P(1+D+D^2+D^3)$ components are within distance three
of a partial one. Thus at most $HP$ of the $2A$ incidences lie
outside the tuples. Each tuple uses $2TD$ incidences, which proves
\eqref{eq:tuplebound}.

Use the digit labels and orders of these $N$ tuples as in the tests.
For each $g$, the blocks on the edge of type $g$ between $L_1$
and $R_1$ give a partial injection on the tuples. Each source
component and each target component has just one block on this
edge, and no component is shared. A source is omitted only if its
block has its other incidence outside the tuples, so at most $HP$
sources are omitted per map. The forbidden tests on tuples now
give both conditions of Section~\ref{sec:dyadic}.

Take $\theta=1/100$ and $\zeta=10^{-75}$. By
Theorem~\ref{thm:integergap}, at every size
\[
                     n=2TD M\cdot 4^h
\]
at least one of the following conditions holds.
\begin{equation}\label{eq:twoevents}
      \text{more than }\zeta n\text{ points in bad blocks},
            \qquad\text{or}\qquad P>\zeta n/M .
\end{equation}
In fact if both fail then
$(1-\zeta)n/M\le A\le n/((1-\theta)M)$, so
\[
   2(1-\zeta-H\zeta/2)\cdot4^h\le N\le
                 2(1-\theta)^{-1}\cdot4^h ,
     \qquad
   \frac{HP}{N}\le
        \frac{TD H\zeta}{1-\zeta-H\zeta/2}.
\]
For $T=48$ and $D=58$, we have $H<12\cdot10^6$.
Thus $1-\zeta-H\zeta/2>0.9$, $2/(1-\theta)<2.2$ and
the last expression is less than $10^{-60}$. This contradicts
Theorem~\ref{thm:integergap}. Both thresholds were fixed before
choosing $d$ and $M$.

\subsection{Counting all avoiders at twice the length}

The next estimates compare the two events
in \eqref{eq:twoevents} with \eqref{eq:highlog}.
Throughout, $d$ and then $M$ are taken large but remain
fixed as $n$ grows.

\paragraph{A choice of the good blocks.}
For the moment ignore digit labels. Call a nonempty member of $Y$
\emph{suitable} if its size is at least $(1-\theta)M$, it is
recognized as in Section~\ref{sec:blocks}, and it admits
a gridding in $U$ with both extreme rows having at most
$2/d$ of its points each. The two tags using the first
and last positions of a recognized block give a witness
covering all its positions and, by the row condition,
at least $1-4/d$ of its values. Indeed, each tag meets both
extreme rows and so its value span covers all interior rows. For this count, the good blocks are exactly the suitable
blocks with a constant digit label. Choose one such witness
in each of them.

At $z>0$ give a nonempty block $\beta$ weight $z^{|\beta|}$.
The total weight of a finite set of such blocks is its ordinary
generating polynomial evaluated at $z$. We use a larger argument
for unsuitable blocks, so that we can penalize their total length.
Write
\[
 R=d^{-2},\qquad r=(d-1)(d-4)/2,\qquad
 z_0=R M^{(r-2)/M},\qquad
 z_1=R M^{(r-2)/((1-\theta)M)} .
\]
For $d$ and then $M$ sufficiently large,
\begin{equation}\label{eq:blockmass}
      K\left(\sum_{\beta\ \mathrm{suitable}} z_0^{|\beta|}
          +\sum_{\substack{\beta\in Y\setminus\{\emptyset\}\\
                           \beta\ \mathrm{unsuitable}}}
                         z_1^{|\beta|}\right)<1/2.
\end{equation}
Indeed at $R$ the total mass tends to zero with $d$, by
Lemma~\ref{lem:tagcounts}. With $d$ fixed, the total mass
at $z_0$ through length $M$ tends to the full mass at $R$.
For lengths up to $M/\log M$ use dominated convergence,
since the extra factor is at most $e^{r-2}$. Above this
threshold the sum is
$O_d(M^{1-r+r-2}(\log M)^r)$ by the same lemma.
The identical argument at $z_1$ through lengths below
$(1-\theta)M$ gives the same limit, since there the extra
factor is still at most $M^{r-2}$.
On the remaining lengths unsuitable blocks have exponentially
small normalized counts. For failure of recognition this is
Lemma~\ref{lem:tagcounts}. For the extreme rows, prescribe
all margins as in its proof. If a specified row has length
more than $2j/d$ in total length $j$, the column words give
that many labels of this row with exponentially small
probability, by the binomial upper tail. The polynomially
many margin choices preserve that bound. Thus the remaining
unsuitable mass at $z_1$ tends to zero, proving
\eqref{eq:blockmass}.

\paragraph{Counting the edge data.}
To specify a colored permutation in $\mathcal F$ we give the
following data.
\begin{enumerate}
\item For each edge of $\Gamma$ give the number of points, a
skeleton in $X$, and the ordered list of its nonempty blocks
in $Y$, determining its entire uncolored edge projection.
\item Give the digit labels in position order on each edge. These cost only a polynomial in $n$ because of the run
bound. In particular there are at most $23TD$ blocks which
are suitable but use more than one digit. Such a block contains
one of the at most $23$ changes of digit along its edge.
\item On each of the $2T$ strips read the points in order along
its axis and record the edge of each point. This gives a word
on the $D$ incident edges. The lengths are
determined by the edge data, and all words together cost
at most $D^{2n}$ choices.
\end{enumerate}
The words on the strips recover the
ordered lists of positions and values of each edge. Its projection
matches the two lists and the digit labels then give the colors.
Multiple descriptions of one permutation only increase our upper bound. With $b$ points in unsuitable
blocks, the first two items have at most
\begin{equation}\label{eq:edgeupper}
                   n^{O(1)} z_0^{-n}(z_0/z_1)^b
\end{equation}
choices. To see this, weight each suitable block by $z_0$
per point and each unsuitable block by $z_1$ per point.
With $m$ blocks on one edge, the skeleton costs at most
$K^m$, so the sum of the weights of all such lists and
skeletons is bounded by $2^{-m}$ by \eqref{eq:blockmass}.
Sum the geometric series over $m$ on each of the fixed
number of edges, allowing empty lists. This gives
\eqref{eq:edgeupper}. It also proves a finite exponential
bound on the colored class.

\paragraph{Many points in bad blocks.}
In this case we can afford unrestricted interleavings. The
saving will come from the ratio $z_0/z_1<1$, because the stronger
weight bound at $z_1$ is available on unsuitable blocks.
Choose a constant $0<\delta<\zeta$, to be made small below
independently of $d,M$. If at least $\delta n$ points are
in bad blocks, then $b\ge\delta n-23TD M$. For these members
\eqref{eq:edgeupper} and the unrestricted strip words give
an upper bound on the logarithm of their count divided by $n$
of
\begin{equation}\label{eq:badupper}
 2\log(dD)-
       (r-2)\left(1+\frac{\delta\theta}{1-\theta}\right)
                   \frac{\log M}{M}+o(1).
\end{equation}
Here and below the $o(1)$ is as $n\to\infty$ with all parameters
fixed. Since $r/s\to1$ as $d\to\infty$, we take $d$ large
enough to have
\[
             (r-2)\left(1+\frac{\delta\theta}{1-\theta}\right)
                              >s+3.
\]

\paragraph{Many partial components.}
At the second sequence of sizes, if fewer than $\delta n$
points are in bad blocks, then $P>\zeta n/M$ by
\eqref{eq:twoevents}. In the concatenation of all strip words
of total length $2n$, delete the two letters for each point in a bad block.
For each good block and each of its strips also omit the letters of points
outside the span of its chosen witness on that axis.
This omits in all at most $2n(\delta+4/d)$ letters.
The remaining word on each strip is a sequence of contiguous
segments, one per component, by disjointness of the interval
unions. The number of segments in all strips is at most
$2A\le2n/((1-\theta)M)$. Each segment uses only the incident
edges of its component, and at least
\[
             P(1-\theta)M(1-4/d)\ge \zeta n/2
\]
letters are in segments with at most $D-1$ available edges.
Here we used $P>\zeta n/M$ and, since $d\ge|\alpha|=256$,
$(1-\theta)(1-4/d)\ge(99/100)(63/64)>1/2$.

Put $\ell=\log(D/(D-1))>0$ and use the binary entropy function
\[
     H_2(x)=-x\log x-(1-x)\log(1-x)
                  \quad (0<x<1),\qquad H_2(0)=H_2(1)=0.
\]
For $0\le i\le k$ the bound $\binom ki\le\exp(kH_2(i/k))$
follows by considering the term with $i$ successes in the binomial
distribution of parameter $i/k$. The function $H_2$ is increasing
up to $1/2$.
The positions of the omitted letters cost at most
$\exp(2nH_2(\delta+4/d)+o(n))$ choices for
$\delta+4/d<1/2$. There are at most $D$ choices for each omitted letter. Let $p=1/((1-\theta)M)<1/2$. There are at most
$2np$ segments, specified by cuts in at most $2n+2T$ places.
Strip boundaries can also be specified in polynomially many ways.
Give the subset of incident edges for each segment, with at most
$2^D$ choices. The number of choices for the cuts and subsets is at most
$\exp(n\psi_M+o(n))$, where
\[
                  \psi_M=2H_2(p)+2pD\log 2\longrightarrow0
                            \quad (M\to\infty).
\]
Each of the at least $\zeta n/2$ letters in partial components
has at most $D-1$ choices in place of $D$. All other letters,
including omitted ones, have at most $D$ choices. This gives at most
\[
       D^{2n}
       \exp\left(\left(2H_2(\delta+4/d)+\psi_M
                            -\tfrac12\zeta\ell\right)n+o(n)\right)
\]
choices for all the strip words, including the omitted letters.
This bound only needs existence of a suitable segmentation.
It makes no assumption that the word determines the components.

Choose $\delta$ small enough that $2H_2(\delta)<\zeta\ell/16$,
then $d$ large, and finally $M$ large,
so that $2H_2(\delta+4/d)+\psi_M\le\zeta\ell/4$,
and so that the earlier conditions hold. Using
\eqref{eq:edgeupper} and summing over $b$ yields a bound on
the logarithm of the count divided by $n$ of
\begin{equation}\label{eq:partialupper}
         2\log(dD) -(r-2)\frac{\log M}{M}
                         -\zeta\ell/4 + o(1).
\end{equation}
Increase $M$ further if needed to have
$(s+3-(r-2))(\log M)/M<\zeta\ell/4$.

\begin{proof}[Completion of the proof of Proposition~\ref{thm:coloredgap}]
Fix these parameters. At the second sequence
of sizes $n=2TD M\cdot 4^h$, the union of the two counted
families covers every member by \eqref{eq:twoevents}. In this application
the cutoff for the fraction of points in bad blocks is $\delta<\zeta$, so all members with
fewer than $\delta n$ points in bad blocks satisfy the second event.
Inequalities \eqref{eq:badupper} and \eqref{eq:partialupper}
give
\[
  \limsup_{h\to\infty}\frac{\log b_{2TD M\cdot4^h}}{2TD M\cdot4^h}
       \le 2\log(dD)-(s+3)\frac{\log M}{M}.
\]
At the first sequence $n=TD M\cdot4^h$ the corresponding
lower limit is at least $2\log(dD)-(s+2)(\log M)/M$
by \eqref{eq:highlog}. We can therefore take
\begin{equation}\label{eq:uv}
       u=(dD)^2 M^{-(s+3)/M},\qquad
       v=(dD)^2 M^{-(s+2)/M}.
\end{equation}
The family counted by $J_h$ supplies at least $v^{m_h}$ examples
with equal color counts for every $h\ge1$. Inequality
\eqref{eq:edgeupper}, summed over $b$ and multiplied by $D^{2n}$,
gives the claimed exponential bound at every length.
\end{proof}

\section{From colored to ordinary permutations}\label{sec:ordinary}

We now have an exponentially bounded class of colored permutations,
with $b_{m_h}\ge v^{m_h}$ and
$\limsup_h b_{2m_h}^{1/(2m_h)}\le u<v$. Simply forgetting colors
could lose an exponential factor. We introduce a new collection
of blocks that carry color information. We shall forbid ordinary
patterns of two kinds. The first list ensures a decomposition into
blocks. The second uses tags inside the blocks to enforce the
colored prohibitions.

\subsection{Choosing the available blocks}

Use the grids and tags of Section~\ref{sec:blocks} for a fixed
permutation $\alpha$ of length at least two and a finite nonempty
alphabet $I$. As before, the weight of a block $\beta$ at $z$ is
$z^{|\beta|}$. We want to give each color nearly the same total
weight in long recognized blocks, leaving arbitrarily little weight
on short or unrecognized blocks.

\begin{lemma}\label{lem:tune}
Fix $t>0$, $0<\theta<1$ and $0<\xi<t$. One can choose a grid width $d$, a maximum length $M$ and
a rational $0<z<1$, together with a finite class $Y\subseteq\bigcup_i U_i$
of permutations of lengths at most $M$, having the following properties.
Let $G_i$ consist of the recognized members of $Y\cap U_i$
of length at least $(1-\theta)M$. Let $E$ consist of all nonempty
members of $Y$ outside $\bigcup_iG_i$. In particular a short
block belongs to $E$ even if it contains tags at both ends. The $G_i$ are disjoint, and
\[
 t-\xi<\sum_{\tau\in G_i}z^{|\tau|}<t,\qquad
                    \sum_{\tau\in E}z^{|\tau|}<\xi .
\]
\end{lemma}
\begin{proof}
Take $d$ so large that the first sum in Lemma~\ref{lem:tagcounts}
at $R$ is below $\xi/(4|I|)$ for each $i$, and
$s<(r-1)/(1-\theta)$. Choose $s<c<(r-1)/(1-\theta)$.
For $M$ a large multiple of $d^2$ use
\[
                         z=R\,M^{c/M}.
\]
At $j=M$, the total recognized weight in each $U_i$ tends
to infinity by the lower bound. The total weight in $U_i$
at lengths $1\le j<(1-\theta)M$ tends to its sum at $R$.
Indeed up to $M/\log M$ the extra factor $M^{cj/M}$ is bounded
by $e^c$, and the remaining tail is
$O_d(M^{1-r+c(1-\theta)}(\log M)^r)$, tending to zero.
The unrecognized weight at lengths $(1-\theta)M\le j\le M$
tends to zero by the exponential estimate.

For each $i$ take an initial segment of $U_i$ in length order,
breaking ties lexicographically, stopping just before the total
weight in $G_i$ would exceed $t-\xi/3$. We reach this cutoff
by length $M$. The weight of any one eligible block is at most
$z^{(1-\theta)M}=o(1)$, so for large $M$ the accumulated weight is
strictly between $t-\xi$ and $t$. Take the union of these initial
segments. They are closed under taking patterns, and by
Lemma~\ref{lem:tag} a recognized member of $U_i$ cannot be in
$U_j$ for $j\ne i$. The union therefore preserves every good
weight. Summing the short and unrecognized weights over colors
gives less than $\xi$ for all sufficiently large $M$.
All inequalities are strict for these fixed finite sets of
blocks, so a sufficiently close rational approximation to $z$
preserves them.
\end{proof}

\subsection{Parameters for the ordinary class}

Use Proposition~\ref{thm:coloredgap}. Take $I$ to be the set of point colors $(e,a)$ in that
proposition.
The class obtained by forgetting the colors in $\mathcal F$
omits some permutation
$\alpha'$ of length at least two, since there are at most $b_j$
distinct underlying permutations in $S_j$ and $j!$ grows faster than any exponential.
Set
\[
  X'=\Av(\alpha'),\qquad K'=K(|\alpha'|),
  \qquad u<b<1/t<v
\]
with $b,t$ positive rationals. In particular $t b<1<t v$.
The weight $t$ per colored point makes the upper estimate
exponentially small and the lower estimate exponentially large.
Define $f_k=t^k b_k$, including $f_0=1$. Then $f_k\le C^k$ for
$C=\max\{1,t|I|K'\}$.

\paragraph{Extending the upper estimate to a short interval.}
An inflation with nearly equal block lengths can have slightly more
than $2m_h$ long blocks at the length where we need an upper bound.
We therefore extend the estimate at $2m_h$ to a short interval
on its right. For $k\ge m$ we have
\begin{equation}\label{eq:extend}
     f_k\le\binom{k}{m}^{\!2} f_m C^{k-m}.
\end{equation}
Indeed, a colored permutation is specified by its restrictions
to two complementary sets of $m$ and $k-m$ points and the
sets of positions and values of the first restriction. Both
restrictions belong to $\mathcal F$. Each pair of coordinate
sets and each pair of restrictions gives at most one permutation,
and the weights multiply.

Choose rationals $\eta\in(0,1/2)$ and $q>1$ sufficiently close
to $0$ and $1$, respectively, that, with $\chi=\log q$, we have
\begin{equation}\label{eq:eta}
      \log(tb)+2(1+\eta)H_2(\eta)+\eta\log C<-2\chi.
\end{equation}
This is possible by continuity at $\eta=0$. At $m=2m_h$ we have
$f_m\le(tb)^m$ for all sufficiently large $h$. Therefore
\begin{equation}\label{eq:shortinterval}
        f_k\le e^{-2\chi m}\qquad (m\le k\le (1+\eta)m)
\end{equation}
by \eqref{eq:extend}, since $(k-m)/k\le\eta$.

Put $\theta'=\eta/8$ and take a positive rational $\xi<t$
small enough that
\begin{equation}\label{eq:xi}
\begin{gathered}
 v(t-\xi)>1,\qquad 4K'\xi<1,\qquad
 -2(2+\eta)\log(1-\sqrt{K'\xi})<\chi,\\
              \log(4C)+(\eta/4)\log(4K'\xi)<0.
\end{gathered}
\end{equation}
All four follow by taking $\xi$ sufficiently close to zero.
Apply Lemma~\ref{lem:tune} with $\alpha'$, $I$, $t$, $\theta'$
and $\xi$. Denote the new parameters and sets by
$d',L',M',z',Y',U'_i,\mathcal T'_i,G'_i,E'$. Primes distinguish
these parameters from those used to construct $\mathcal F$.
Thus $G'_i$ consists of the recognized members of $Y'\cap U'_i$
of length at least $(1-\theta')M'$, and
\begin{equation}\label{eq:weights}
    t-\xi<W_i=\sum_{\beta\in G'_i}(z')^{|\beta|}<t,\qquad
         \sum_{\beta\in E'}(z')^{|\beta|}<\xi .
\end{equation}

\subsection{The ordinary forbidden patterns}\label{sec:list}

Let $a=|\alpha'|$. Define $B$ to be the union of the following
two lists of ordinary permutations.
\begin{enumerate}
\item All nonempty permutations of length at most $\Lambda(a,M')$
outside $X'[Y']$.
\item For each forbidden colored pattern defining $\mathcal F$,
all inflations of its underlying permutation in which each point
of color $i$ is replaced by one tag from $\mathcal T'_i$.
\end{enumerate}
The first list defines $X'[Y']$ by Lemma~\ref{lem:finiteinfl}.
This class is proper since the exponential bound on skeletons,
the finiteness of $Y'$ and the at most $2^n$ compositions of $n$
give an exponential bound. Thus $B$ is nonempty, finite, and
uses only classical patterns. Write $\mathcal A=\Av(B)$ and
$a_n=|\mathcal A\cap S_n|$.

\begin{lemma}\label{lem:decode}
Inflating every point of color $i$ in a member of $\mathcal F$
by an arbitrary block of $G'_i$ gives a member of $\mathcal A$.
All these inflations, including both the colored input and the
choice of every block, are distinct.

Conversely, consider any representation in $X'[Y']$ of a member
of $\mathcal A$. Delete the skeleton entries whose blocks belong
to $E'$, and color each of the remaining entries by the $i$ for
which its block lies in $G'_i$. The resulting colored permutation
belongs to $\mathcal F$.
\end{lemma}
\begin{proof}
In every such representation each tag lies in one block by
simplicity and containment of $\alpha'$. Two tags in one block
have overlapping value spans by Lemma~\ref{lem:tag}. In an occurrence
of a pattern from the second list, distinct constituent tags have
disjoint value spans. They would therefore use distinct blocks, each
of the indicated color. Since forgetting the colors in $\mathcal F$ gives a subclass of
$X'$, an inflation as in the first assertion belongs to $X'[Y']$
and could violate the list only if the colored input contained a
forbidden pattern.

In such an inflation join any two occurrences of tags whose closed
value spans intersect, using all tag occurrences as vertices.
The connected components correspond exactly to the blocks, as
each block contains a tag and any two tags within it are joined.
The position span of all points in each component gives the entire
block, since its first and last positions are both used by tags.
The color is unique by Lemma~\ref{lem:tag}. This recovers all the
data from the ordinary permutation.

Finally, after deleting blocks in $E'$ from an arbitrary representation,
each surviving block supplies a tag of its indicated color. Any forbidden
colored occurrence could be inflated using those tags, violating the
second list. This proves the converse.
\end{proof}

\subsection{Counting inflations with short or unrecognized blocks}

Take $m=2m_h$ and
\[
                n_h^-=\lfloor(1+\eta/3)M'm\rfloor .
\]
In a representation with $k$ blocks from the $G'_i$ and $j$
blocks from $E'$, each block has at most $M'$ entries and each
of the first kind has at least $(1-\theta')M'$. Consequently
\[
          k+j\ge (1+\eta/4)m,\qquad k\le (1+\eta)m
\]
for all large $h$. The first inequality absorbs the rounding error
and the second uses $(1+\eta/3)/(1-\eta/8)<1+\eta$.

For fixed $k,j$ count all representations with these block counts,
giving each the weight $(z')^{n_h^-}$, the product of its block
weights. Their total weight is bounded by
\begin{equation}\label{eq:outerbound}
                      \binom{k+j}{j}^{\!2}f_k(K'\xi)^j .
\end{equation}
By Lemma~\ref{lem:decode} the first kind of block gives a
colored skeleton in $\mathcal F$ on $k$ entries. Summing its
block weights over all possible lengths gives at most
$b_kt^k=f_k$. The other entries induce a pattern of $X'$, with
at most $(K')^j$ choices and total block weight at most $\xi^j$
per choice. Choose the $j$ positions and the $j$ values of the second kind
of block in the skeleton of length $k+j$. Together with the two
patterns these choices determine the whole skeleton. This gives \eqref{eq:outerbound}, even
if an ordinary permutation has many representations.

For $k\ge m$ we have \eqref{eq:shortinterval}. Summing
\eqref{eq:outerbound} over all $j\ge0$ gives at most
\[
    f_k\left(\sum_{j\ge0}\binom{k+j}{j}
                     (\sqrt{K'\xi})^j\right)^2
       = f_k(1-\sqrt{K'\xi})^{-2(k+1)}
       \le e^{-\chi m}
\]
by \eqref{eq:xi}. Here squaring the series includes all the
required terms on the diagonal, and $k+1\le(2+\eta)m$.
For $k<m$ the total number of blocks forces $j\ge\eta m/4$.
Using $\binom{k+j}{j}^2\le 4^{k+j}$, the sum over all such
$k,j$ is bounded by
\[
                m(4C)^m\sum_{j\ge\eta m/4}(4K'\xi)^j,
\]
which is exponentially small in $m$ by \eqref{eq:xi}.
Thus for some $\gamma_->0$ and all large $h$ we have
\begin{equation}\label{eq:outerlow}
              a_{n_h^-}(z')^{n_h^-}\le e^{-\gamma_- m_h}.
\end{equation}

\subsection{A lower bound at a prescribed length}

Use the rational probabilities and mean length
\[
     p_{i,\beta}=\frac{(z')^{|\beta|}}{W_i}\quad(\beta\in G'_i),
     \qquad
     \mu=\frac{1}{|I|}\sum_{i\in I}\sum_{\beta\in G'_i}
                          p_{i,\beta}|\beta|.
\]
We have $(1-\theta')M'\le\mu\le M'$. Set
$n_h^+=\lfloor\mu m_h\rfloor$. Each of the $J_h\ge v^{m_h}$
examples in \eqref{eq:highcount} contains exactly
$k=m_h/|I|=M4^{h-1}$ points of each color $i$.

At the $k$ positions of color $i$, choose blocks from $G'_i$
independently with distribution $p_{i,\beta}$. Prescribe
the multiplicities by rounding $k p_{i,\beta}$ down, then
assigning all remaining positions of that color to a longest
block in $G'_i$. All rounding errors are bounded independently
of $h$ since the block lists are fixed. The total length $Q_h$
is the same for every arrangement with these multiplicities
and satisfies
\[
     0\le Q_h-\mu m_h=O(1).
\]
For each color the probability of these multiplicities is
at least $k^{-O(1)}$. Indeed for $l_\beta=kp_{i,\beta}+O(1)$
with sum $k$, Stirling's formula gives
\[
 \log\left(\frac{k!}{\prod_\beta l_\beta!}
                 \prod_\beta p_{i,\beta}^{\,l_\beta}\right)
    =-\sum_\beta l_\beta\log\frac{l_\beta}{k p_{i,\beta}}
                    +O(\log k)=O(\log k),
\]
since the list is finite and each probability is positive.
For any fixed input, the probability of a given block arrangement
is its weight divided by $\prod_i W_i^k$. By the injectivity in
Lemma~\ref{lem:decode}, the total contribution satisfies
\[
 a_{Q_h}(z')^{Q_h}
 \ \ge\ J_h\,m_h^{-O(1)}\prod_{i\in I}W_i^k
 \ \ge\ m_h^{-O(1)}[v(t-\xi)]^{m_h}.
\]
Deleting the maximum successively gives at most $Q_h^{Q_h-n_h^+}$
preimages of a given permutation. At each step we need only specify the position of the
deleted maximum to reverse it. As $Q_h-n_h^+=O(1)$ and
$z'<1$, the weighted lower bound loses at most another
polynomial factor. Since $v(t-\xi)>1$, there is a constant $\gamma_+>0$
such that for all sufficiently large $h$,
\begin{equation}\label{eq:outerhigh}
             a_{n_h^+}(z')^{n_h^+}\ge e^{\gamma_+m_h}.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}, apart from effectivity]
For the fixed list in Section~\ref{sec:list} put
\[
       c_+=\mu P_0,\qquad
       c_-=2(1+\eta/3)M'P_0,\qquad \lambda=1/z'.
\]
These are positive rationals. Since
$(1-\eta/8)M'\le\mu\le M'$ and $0<\eta<1/2$, we have
$2<c_-/c_+\le 2(1+\eta/3)/(1-\eta/8)<3$.
Both lengths $n_h^\pm=\lfloor c_\pm4^h\rfloor$ are at most
$3M'm_h$. Equations \eqref{eq:outerlow} and \eqref{eq:outerhigh}
therefore give
\[
 \limsup_h a_{n_h^-}^{1/n_h^-}
 \le \lambda e^{-\gamma_-/(3M')}
 < \lambda
 < \lambda e^{\gamma_+/(3M')}
 \le\liminf_h a_{n_h^+}^{1/n_h^+}.\qedhere
\]
\end{proof}
\clearpage
\section{A finite prescription for the counterexample}\label{sec:effective}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]

We collect the choices into one prescription for $B$. It is
finite, though much too large for practical enumeration.
No undecided growth-rate comparison enters its definition.
Use the digit order $00,01,10,11,*$ and break ties
lexicographically. In particular, order the $24$ paired symbols
lexicographically before taking rotations. Use the first available tag words and
sign vectors satisfying the conditions, with $-<+$.
Set $L=d(d(d-1)+3)+d$ for each grid width $d$.
In intermediate grid columns take the first column's
extreme signs. Order the two pairings as displayed, and the
rotations by the first symbol. Order strips by index within
each side and order edges by their endpoints, with the identity
edge first and then the ten maps in the order of the
three groups defining $G$, breaking ties lexicographically on
their arrays. Order colors $(e,a)$ first by edge and then by digit.
Use the first identity edge at a strip as reference.
For the edge projections take $\alpha$ from Lemma~\ref{lem:skelalpha}.
The two applications of Section~\ref{sec:blocks} use different
parameters, as summarized below.
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{@{}lll@{}}
\hline
 & Edge projections (Section~\ref{sec:encodegap}) & Encoding colors (Section~\ref{sec:ordinary})\\
\hline
Skeleton class & $X=\Av(\alpha)$ & $X'=\Av(\alpha')$\\
Available blocks & nonempty members of $Y$ & nonempty members of $Y'$\\
Grid width & $d$ & $d'$\\
Tag length & $dL$ & $d'L'$\\
Maximum block length & $M$ & $M'$\\
Use of tags & comparing blocks & recovering a color\\
\hline
\end{tabular}
\end{center}

\paragraph{Choosing the blocks on each edge.}
Use $T=48$, $D=58$, $\theta=1/100$ and $\zeta=10^{-75}$.
With $H$ from \eqref{eq:tuplebound},
$1-\zeta-H\zeta/2>0.9$ and
$TDH\zeta/(1-\zeta-H\zeta/2)<10^{-60}$.
Use $K=K(256)$ from Section~\ref{sec:mt}. Choose a positive rational $\delta<\zeta$
with $2H_2(\delta)<\zeta\ell/16$.
Search over multiples $d$ of $20$ with $d\ge256$ and positive
multiples $M$ of $d^2$. In particular $M>10$ and $z_0<z_1$,
since $r-2=d(d-5)/2>0$. Also $(\log x)/x$ decreases for
$x\ge d^2$, so
\[
 \log z_1=-2\log d+\frac{r-2}{1-\theta}\frac{\log M}{M}
 \le \left(-2+\frac{1-5/d}{1-\theta}\right)\log d<0 .
\]
Require \eqref{eq:blockmass},
$(r-2)(1+\delta\theta/(1-\theta))>s+3$,
$\delta+4/d<1/2$ and, with $p=1/((1-\theta)M)$,
\begin{align*}
 2H_2(\delta+4/d)+2H_2(p)+2pD\log 2 &<\zeta\ell/4,\\
 (s+5-r)(\log M)/M &<\zeta\ell/4,\\
 \frac{\log |U\cap S_M|}{M}
 +\frac{2}{DM}\log\frac{(DM)!}{(M!)^D}
               &> 2\log(dD)-(s+2)\frac{\log M}{M}.
\end{align*}
The terms in $p$ bound the cost of specifying the segments. The last inequality
is \eqref{eq:highlog} with the exact count \eqref{eq:highcount}.
Proposition~\ref{thm:coloredgap} gives a pair satisfying all these tests.
Use the colored exclusions of Section~\ref{sec:encodegap},
$P_0=TDM$ and $u,v$ in \eqref{eq:uv}.

\paragraph{Choosing the blocks that encode colors.}
Find the first missing $\alpha'$ by testing all colorings of successive
permutations, starting at length two. This terminates by
part~\ref{it:finite} of Proposition~\ref{thm:coloredgap}. Use the parameters
of Section~\ref{sec:ordinary}. In order, choose $b,t$ with
$u<b<1/t<v$, then $\eta,q$ satisfying \eqref{eq:eta}, then
$\xi$ satisfying \eqref{eq:xi}. Use $\theta'=\eta/8$.
For the new blocks search over grid widths $d'$ admissible for
$|\alpha'|,|I|$, multiples $M'$ of $(d')^2$, rational numbers
$0<z'<1$, and initial segments of each $U'_i$ in length order
through $M'$, including the singleton and breaking ties
lexicographically. Take their union for $Y'$. Test
\eqref{eq:weights} by enumerating the finitely many blocks,
griddings and occurrences of tags. Lemma~\ref{lem:tune} proves
that these tests can be met.

In each search increase a common bound on the integers,
numerators and denominators, testing candidates lexicographically
at each stage. All weights are real algebraic. Each logarithmic
inequality compares rational linear combinations of logarithms
of positive algebraic numbers. Clearing denominators and
exponentiating reduces it to an exact comparison of real algebraic
numbers.

\paragraph{Enumerating the tests.}
For each edge projection use all patterns outside $X[Y]$ through length
$\Lambda(256,M)$, assigning the given edge and all possible
digit labels. Membership in an inflation class with finite blocks
is decidable by inspecting all interval partitions. For the remaining
tests enumerate the colored permutations on at most the number of
points used by the test and all assignments of its named points
onto the permutation, allowing identifications whenever permitted.
The conditions on arrows use the finite-state search of
Section~\ref{sec:dyadic}. These instructions determine the finite
colored list in Section~\ref{sec:encodegap}. Finally use the two
ordinary lists of Section~\ref{sec:list}.

One witness uses at most $2dL$ points. Five tuples use at most
$5\cdot 2T\cdot D$ witnesses, enough also for a walk with seven visits
or a chain of $D+1$ witnesses. Thus the colored exclusions have length
at most $A_*=\max\{25,\Lambda(256,M),20TDdL\}$. Each tag used to
encode a color has length $d'L'$, so
\[
           \max_{\beta\in B}|\beta|
           \le \max\{\Lambda(|\alpha'|,M'),\,A_* d'L'\}.
\]
The basis itself is obtained by retaining only the minimal
members of $B$ under containment. All choices are independent
of $h$. The formulas for $c_+,c_-,\lambda$ use only these
parameters and finite sums, completing the algorithm.
\end{proof}

\end{document}